\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=23mm,bottom=23mm,headheight=15pt]{geometry}
\usepackage{iftex}
\ifPDFTeX
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\else
\usepackage{fontspec}
\fi
\usepackage[english]{babel}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr}
\usepackage[expansion=false]{microtype}
\usepackage{hyperref}
\definecolor{navy}{HTML}{15334B}
\definecolor{teal}{HTML}{006C70}
\hypersetup{colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal,filecolor=teal,
 pdfauthor={Przemysław Lepiarz},pdftitle={Odd-cycle packings without a length restriction}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\kP}{\kappa_{\rm P}}
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{navy}Odd-cycle packings\\[4pt]
without a length restriction\par}
\vspace{7pt}
{\large Przemysław Lepiarz\par}
\vspace{4pt}
{\small\color{teal}Preprint v1 \enspace$\cdot$\enspace Repository release v4.0 \enspace$\cdot$\enspace December 2026\par}
\vspace{3pt}
{\small \href{https://doi.org/10.5281/zenodo.25710918}{DOI 10.5281/zenodo.25710918}
\enspace$\cdot$\enspace
\href{https://github.com/przemeqq/quantum-network/tree/v4.0/paper/v4.0}{Supplements and certificates}\par}
\end{center}
\begin{abstract}
For a graph with non-negative edge weights totalling $W$ and a
fractional packing of odd cycles of weight $b>0$, we prove
$\kP\le W-b+b^2/[4(W-2b)]$. We remove the upper bound on cycle length
from Theorem~23 of Wang, Cao, Li and Gao.
For $W>3b$ we characterise equality and all optimal pseudometrics
in the equality case. For any ratio $W/b>3$ and any odd $m>2W/b-3$
we construct a connected example attaining the bound in which
reaching packing weight $b$ requires a cycle of length $m$.
The main step is a joint mass test for a triangle and a second cycle.
We prove the local inequality in this step in two ways, by polynomial
identities and by a direct inequality argument.
The fixed-diameter estimates use exact rational certificates.
They are required both for the unrestricted packing theorem and
for its application to incompatible even cycles.
\end{abstract}
\tableofcontents

\section{The theorem and the role of the weights}

Let $G=(V,E)$ be a finite simple graph, $w_e\ge0$ and
$W=\sum_{e\in E}w_e$. A pseudometric $d$ on $V$ is admissible if it
satisfies the Ptolemy inequality for all quadruples of points and the
mass test for all masses $a_i\ge0$, respectively,
\begin{equation}\label{weights:mass}
 d_{ij}d_{k\ell}\le d_{ik}d_{j\ell}+d_{i\ell}d_{jk},\qquad
 \sum_{i<j}a_i a_j d_{ij}\le\frac{(\sum_i a_i)^2}{4}.
\end{equation}
Let $\kP(G,w)=\max_d\sum_{ij\in E}w_{ij}d_{ij}$ over such tables.
Two unit masses give $d_{ij}\le1$, so compactness ensures that the
maximum exists. Points at distance zero can be identified by adding
their masses.

A fractional packing assigns to each simple odd cycle $C$ a weight
$\lambda_C\ge0$, subject to $\sum_{C\ni e}\lambda_C\le w_e$ on each edge.
We call a cycle packed if it has positive weight. Let
$b=\sum_C\lambda_C>0$. Summing the constraints over the edges gives
$3b\le\sum_C\lambda_C |C|\le W$.

\begin{thm}\label{weights:main}
Every such packing gives
\begin{equation}\label{weights:bound}
 \boxed{\displaystyle\kP(G,w)\le W-b+\frac{b^2}{4(W-2b)}.}
\end{equation}
If $W>3b$, equality holds if and only if there is a partition of the
vertices into three classes $A,B,S$ with total weights between the
classes $(W_{AB},W_{AS},W_{BS})=(W-2b,b,b)$.
Then $\operatorname{MaxCut}(G,w)=W-b$.
After discarding vertices with no incident positive weight and identifying
points at distance zero, every optimal pseudometric in the equality case
has exactly three sites. With the classes labelled appropriately,
its distances are
\[
 d_{AB}=1-u^2,\qquad d_{AS}=d_{BS}=(1+u)/2,\qquad
 u=\frac{b}{2(W-2b)}.
\]
In such a partition each packed cycle visits $S$ once, and its remaining
vertices alternate between $A,B$.
\end{thm}

\begin{proof}
If $W=3b$, each packed cycle has three edges and every capacity is
fully used. Three unit masses in~\eqref{weights:mass} give a perimeter
of at most $9/4$. Multiplying by the cycle weights and adding gives
$9b/4$, the right-hand side of~\eqref{weights:bound}.

For $W/b\ge4$, apply Theorem~\ref{len:main} in Appendix~\ref{len:packing}.
For $3<W/b<4$ we apply Theorem~\ref{weights:mixed-range} below.
In both ranges the distribution of each cycle among the classes also
follows from the weight profile itself. Each packed odd cycle must use at least
two edges incident with~$S$, since the positive-weight edges on $A,B$
form a bipartite graph. The total capacity of those edges around $S$ is
exactly $2b$. Hence each packed cycle uses exactly two such edges.
\end{proof}

\paragraph{Choosing a packing.}
For fixed $W$, the right-hand side of~\eqref{weights:bound} is strictly
decreasing on $0\le b\le W/3$. Its derivative is
\[
 -\frac{(2W-3b)(W-3b)}{2(W-2b)^2}.
\]
We may therefore maximise $b$. In the equality case there can be no
packing of greater weight. Also, every cut leaves out weight at least
$b$ because it omits at least one edge of each packed cycle.

\paragraph{Relation to earlier bounds.}
Theorem~23 of Wang, Cao, Li and Gao~\cite{wang} assumes
$|C|\le 2W/b-3$ for every packed cycle and gives a sufficient
condition for equality. Corollary~\ref{weights:mixed-sharp} below
shows that some extremisers require a cycle violating that restriction.

Grenfell~\cite[Theorem~A.1]{grenfell} proves a related bound for
distances realised in a CAT$(0)$ space, with the mass test on at most
four labels. Write $M=\operatorname{MaxCut}(G,w)$ and $\delta=W-M$.
Assuming $M\ge19W/20$, he obtains $M+\delta^2/[4(W-2\delta)]$
without a packing hypothesis and classifies equality for $\delta>0$.
Here $b\le\delta$ by the cut argument above. If $b=\delta$, the
two expressions and the three-class profiles agree. If $b<\delta$,
substitution of $\delta$ for $b$ would strengthen our estimate and
is not justified by the packing. Our proof uses Ptolemy's inequality
and the mass test for arbitrary supports. It imposes no lower bound
on $M/W$. The conclusion concerns $\kP$. A tensor-rank bound requires
a separate transfer argument.

\paragraph{How to check the proof.}
For $W/b=3$ the argument above is complete. For $W/b\ge4$ go directly
to Appendix~\ref{len:packing}, which uses the perimeter bounds in
Appendices~\ref{dia:high-section}--\ref{len:small-diameter} and the
equality lemmas in Appendix~\ref{len:three-section}.
The middle range in Section~\ref{weights:mixed} needs the same
perimeter and equality estimates and one additional comparison.
Section~\ref{wc:section} reduces that comparison to~\eqref{wc:local}.
Either the polynomial certificate there or the analytic argument of
Section~\ref{wc:analytic} suffices for this step.
Section~\ref{weights:even} applies the large-ratio case to even cycles.

\paragraph{Conventions.}
In Sections~\ref{weights:mixed}--\ref{wc:analytic}, $T$ is a triangle,
$W$ the total edge weight and $W(f)$ a local function of a column.
The symbol $D$ always denotes the unscaled diameter. In Section~\ref{weights:mixed}
perimeters are divided by $D$. In the appendices $Y_C$ is unscaled,
so the same normalised excess is $Y_C/D-(|C|-1)$. The half-length
parameter $l$ there becomes $k$ in the appendices.

\section{Packing when \texorpdfstring{$3<W/b<4$}{3 < W/b < 4}}
\label{weights:mixed}

Let $h=W/b$ and $z=h-2$. In this section we assume $3<h<4$,
so $1<z<2$. The length condition $m\le 2h-3$ in Theorem~23
of Wang, Cao, Li and Gao~\cite{wang} permits only triangles in this range.
We compare each longer cycle with a single triangle.

\subsection{Decomposition into pairs of cycles}

Fix an admissible pseudometric $d$ of diameter $D>0$.
When $D=0$, the weighted sum of distances is zero and the inequality
is strict. From now on we measure perimeters in the scale $p=d/D$.
Write
\begin{equation}\label{weights:mixed-parameters}
 \begin{aligned}
  s&=\sqrt{1-D}, & H&=\frac{s}{1-s},\\
  M_z&=\frac{(z+1)s^2+1/(4z)}{D},
   & D(M_z-H)&=\frac{(zs-1/2)^2}{z}.
 \end{aligned}
\end{equation}
For a cycle $C$ of length $2l+1$, let $Y$ be its perimeter, denote
the excess $Y-2l$ by $e_C$, and denote the relative weight
$\lambda_C/b$ by $a_C$.
We have $e_C\le1$ and $\sum_C a_C=1$.
The capacity constraints give $\sum_C a_C(2l+1)\le z+2$.
Bounding each distance at an unused portion of the weight by the
diameter $D$ gives
\begin{equation}\label{weights:mixed-average}
 \sum_{ij\in E(G)} w_{ij}d_{ij}
 \le bD\left(z+1+\sum_C a_C e_C\right).
\end{equation}
It therefore suffices to show $\sum_C a_C e_C\le M_z$, since
$bD(z+1+M_z)=W-b+b^2/[4(W-2b)]$.

The capacity constraints give $\sum_C 2a_C(l-1)\le z-1$. Thus the
packing contains a triangle. Choose a packed triangle of greatest
perimeter and denote it by $T$. Let $X$ be its perimeter and $e_T=X-2$.
Replace the excesses of all triangles by $e_T$. For each cycle $C$
with $l\ge2$ write
\[
 r_l=\frac{z-1}{2(l-1)},\qquad 0<r_l<\frac12 .
\]
After the replacement, the mean is a convex combination of $e_T$
and the values $(1-r_l)e_T+r_l e_C$ for cycles $C$ with $l\ge2$.
The coefficient of the value for $C$ is $a_C/r_l$.
These coefficients sum to $\sum_{C:l\ge2}2a_C(l-1)/(z-1)\le1$.
The remaining coefficient goes to $e_T$.

The single-cycle mass test~\eqref{dia:cycle-mass}, with
parameter $z$ and $l=1$, gives $e_T\le M_z$.
For $0<s\le1/2$, using parameter $a=1/(2s)$ gives $e_T\le M_a=H$.
At $s=0$, the same bound $e_T\le H=0$ follows by letting the
parameter $a$ tend to infinity in the test. If the packing consists
of triangles, the test for $T$ alone gives the required bound on the mean.

\subsection{The joint mass test}

Fix a cycle $C$ with $l\ge2$ and abbreviate $r=r_l$.
Let $P,Q$ be a diameter pair, and let $S_C$ be the sum of $p_{ij}$
over all unordered pairs of positions in $C$. Write
\begin{equation}\label{weights:mixed-F}
 R=\sum_{i\in T,\ j\in C}p_{ij},\qquad F=R-lX-Y+l-1 .
\end{equation}
Define the slacks
\[
 g_C=\sum_{i\in C}(p_{Pi}+p_{Qi})-Y-1,\qquad
 \Phi_C=S_C-lY+l(l-1).
\]
Both are non-negative by Lemma~10 and Theorem~11 of~\cite{wang}.
For the triangle we similarly have $g_T\ge0$ and $\Phi_T=0$.

For $0\le q\le 2r$ let $K=1+(l-1)q$ and
$e(q)=(1-q)e_T+q e_C$. Assign mass $1-q$ to each position of $T$,
mass $q$ to each position of $C$, and mass $z-K$ to each of $P,Q$.
The masses are non-negative, since $2r<1$ and $K\le z$.
If positions represent the same point, add their masses.
The total mass is $2z+1$. Dividing the mass test by $D$ gives
\begin{equation}\label{weights:mixed-test}
 \begin{aligned}
  z(z+1+e(q)) &+q^2\Phi_C+q(1-q)F\\
     &+(z-K)\bigl((1-q)g_T+q g_C\bigr)\\
  &\le \frac{(z+1/2)^2}{D}=z(z+1+M_z).
 \end{aligned}
\end{equation}
Indeed, the contribution from the masses on the cycles is
$(1-q)^2 X+q^2 S_C+q(1-q)R$.
Subtracting $q^2\Phi_C+q(1-q)F$ leaves $K(K+1+e(q))$.
The contribution from the masses on $P,Q$ after subtracting the terms
involving $g_T,g_C$ is $(z-K)(2K+1+e(q))+(z-K)^2$.

When $F\ge0$, apply~\eqref{weights:mixed-test} at $q=0$ and $q=2r$.
Both tests give $e(q)\le M_z$. Since $e(r)=(e(0)+e(2r))/2$, we obtain
\begin{equation}\label{weights:mixed-pair-bound}
 e(r)\le M_z,\qquad
 \text{with equality only if } e_T=M_z.
\end{equation}

\subsection{Bounds on the triangle defects}

Write $x=1-e_T=3-X$ and $y=1-e_C=2l+1-Y$.
Number the triangle positions $0,1,2$.
For $\{i,j,k\}=\{0,1,2\}$ let $\eta_i=1-p_{jk}$ be the defect of
the side opposite position $i$. Then $x=\sum_i\eta_i$.

\begin{lem}\label{weights:mixed-defects}
If $1/4<s<1/2$ and $e(r)\ge M_z$, then $x<2/3$
and $\eta_i<2/5$ for each triangle position $i$.
\end{lem}

\begin{proof}
Let $\epsilon=H-e_T\ge0$ and $t=2s-1/2\in(0,1/2)$.
Estimate~\eqref{len:Ek} in Appendix~\ref{len:small-diameter} gives
$D(e_C-H)\le(l-1)t^2$. For $l=2$, the single-cycle test with
parameter $2$ gives the stronger bound $t^2/2$.
The assumption and~\eqref{weights:mixed-parameters} give
\begin{equation}\label{weights:mixed-epsilon-base}
 (1-r)D\epsilon+\frac{(zs-1/2)^2}{z}
 \le rD(e_C-H).
\end{equation}
Since $r(l-1)=(z-1)/2<1/2$ and $1-r>1/2$,
we have $D\epsilon\le t^2$. This gives $x=1-H+\epsilon<2/3$, since
\[
 D(H-1/3)-t^2=\frac{(4s-1)(7-8s)}{12}>0.
\]

For $l\ge3$ we have $1-r\ge(5-z)/4$. Thus
\begin{equation}\label{weights:mixed-epsilon}
 (5-z)D\epsilon \le 2(z-1)t^2-4(zs-1/2)^2/z.
\end{equation}
For $l=2$, divide~\eqref{weights:mixed-epsilon-base} by $1-r$.
The positive contribution is at most $(z-1)t^2/[2(3-z)]$, hence at most
$2(z-1)t^2/(5-z)$. The coefficient of the subtracted term
$(zs-1/2)^2/z$ is $2/(3-z)\ge 4/(5-z)$.
Thus~\eqref{weights:mixed-epsilon} also holds.

Set $v=t(1-t)$, $B=6+17v$ and $E=4v^2/B$.
We show that the right-hand side of~\eqref{weights:mixed-epsilon}
is at most $(5-z)E$. After expansion it suffices to show
\[
 \left(\tfrac14+v-E\right)z+\frac1z\ge 1+2v-5E.
\]
We have $0\le v\le1/4$ and $0\le E\le v/6$, so the coefficient of
$z$ is positive. The arithmetic--geometric mean inequality gives
the required bound, since
\[
 4\left(\tfrac14+v-E\right)-(1+2v-5E)^2
   =\frac{Ev(18-49v)}{B}\ge0 .
\]
Hence $D\epsilon\le E$.

Take $a=1/(2s)$, with unit masses on the positions of $T$ and
mass $a-1$ on each of $P,Q$. Expanding the triangle test in the
scale $p$, the slack from the upper bound $(a+1/2)^2/D$ is
$a\epsilon-(a-1)g_T\le a\epsilon$.
The weighted sum of distances from position $i$ to these masses satisfies
\[
 R_i=X-1+\eta_i+(a-1)(p_{iP}+p_{iQ})\ge a+1-x+\eta_i.
\]
Adding mass $\delta>0$ at position $i$ gives
\[
 \delta\left(R_i-\frac{a+1/2}{D}\right)
    \le a\epsilon+\frac{\delta^2}{4D}.
\]
Divide by $\delta$ and minimise the right-hand side. When
$\epsilon=0$, take the limit $\delta\to0^+$. Since
$(a+1/2)/D=a+(1+H)/2$, we obtain
\begin{equation}\label{weights:mixed-eta}
 \eta_i\le \frac{1-H}{2}+\epsilon+\sqrt{a\epsilon/D}
       \le \frac{1-H}{2}+\frac{E+\sqrt{aE}}{D}.
\end{equation}

Let $A=D\bigl(2/5-(1-H)/2\bigr)=(5+32t+12t^2)/80$.
We have $A\ge1/16>1/24\ge E$. Since $1/a=1/2+t$,
to obtain the strict bound $\eta_i<2/5$ it suffices to show
$(1/2+t)(A-E)^2>E$. With $N=80B(A-E)$, multiplication by
$12800 B^2$ reduces this inequality to $P(t)>0$, where
\[
 P(t)=(1+2t)N^2-51200v^2B,\qquad \deg P=9 .
\]
Set $t=w/[2(1+w)]$, which for $w\ge0$ covers $[0,1/2)$.
If $P(t)=\sum_{k=0}^9 P_k t^k$, the coefficient of $w^j$
in the polynomial $2^9(1+w)^{15}P(w/[2(1+w)])$ is
\[
 \sum_{k=0}^{\min(j,9)} P_k\,2^{9-k}\binom{15-k}{j-k},
 \qquad 0\le j\le15 .
\]
All 16 coefficients are positive. The smallest is $460\,800$.
The function \texttt{check\_bound} in
\path{paper/v4.0/data/072-dowolne-wagi/sprawdz.py}
checks the formula for these integers.
Thus $P(t)>0$, and~\eqref{weights:mixed-eta} gives $\eta_i<2/5$.
\end{proof}

\subsection{The inequality and equality in the remaining range}

\begin{thm}\label{weights:mixed-range}
If $3<W/b<4$, then for arbitrary lengths of the packed odd cycles,
\begin{equation}\label{weights:mixed-final}
 \kP(G,w)\le W-b+\frac{b^2}{4(W-2b)} .
\end{equation}
Equality holds if and only if there is a partition into three classes
$A,B,S$ with total weights between the classes
$(W_{AB},W_{AS},W_{BS})=(W-2b,b,b)$.
Then $\operatorname{MaxCut}(G,w)=W-b$. On the vertices with incident
positive weight, every optimal pseudometric has three sites after
identifying points at distance zero. With the classes labelled
appropriately,
\[
 d_{AB}=1-u^2,\qquad d_{AS}=d_{BS}=(1+u)/2,\qquad
 u=\frac{b}{2(W-2b)} .
\]
Each packed cycle has one vertex in $S$, and its remaining vertices
alternate between $A,B$.
\end{thm}

\begin{proof}
For each longer cycle it suffices to prove~\eqref{weights:mixed-pair-bound}.
When $y\ge x$ we have $e_C\le e_T\le M_z$, so equality forces $e_T=M_z$.
Now assume $0\le y<x$ and $e(r)\ge M_z$.
When $s\le1/4$, Theorem~\ref{dia:high} gives $e_C\le H$.
Then $e(r)<e_C\le H\le M_z$.
When $s\ge1/2$, we have $e(r)\le1$ and
$M_z\ge M_z|_{s=1/2}=(z+1+1/z)/3>1$.
This leaves $1/4<s<1/2$. Lemma~\ref{weights:mixed-defects} gives
$0\le y<x<2/3$ and $\eta_i<2/5$ for all $i$.
Apply Lemma~\ref{weights:cross} to the pseudometric $p$.
It gives $F\ge0$ for the quantity in~\eqref{weights:mixed-F},
so the joint test gives~\eqref{weights:mixed-pair-bound}.
All terms in the convex combination are at most $M_z$,
so~\eqref{weights:mixed-average} gives the bound.

\paragraph{Equality.}
If equality holds in the convex combination, every term with a
positive coefficient equals $M_z$. Each possibility forces $e_T=M_z$.
We have $s<1/2$, since $e_T\le1$ and $s\ge1/2$ would give $M_z>1$.
From $e_T\le H\le M_z$ and~\eqref{weights:mixed-parameters} we obtain
$e_T=H$ and $s=1/(2z)>0$.

The chosen triangle has half-length parameter $k=1<z$.
Thus Lemma~\ref{len:short-equality} gives three sites $P,Q,S$
with $p_{PQ}=1$ and $p_{PS}=p_{QS}=(1+H)/2$. Its proof needs
only $z>1$ and the strict inequality $k<z$. In particular the
extra mass $z-k$ is positive even here.
Lemma~\ref{len:three} gives $e_C\le H$
for all packed cycles and uniqueness of the diameter pair in the quotient.
At equality the mean of the excesses is $M_z=H$, so each cycle has
$e_C=H$. By the same lemma, each cycle contributes one edge of each
type $AS,BS$, and its other edges join $A$ to $B$.
Equality in~\eqref{weights:mixed-average} forces length $D$ at
every positive unused weight. Since the diameter pair is unique,
all this weight joins $A$ to $B$. Each vertex with incident positive
weight thus lies in one of the three classes. The other vertices
can be assigned arbitrarily. This gives the stated weight profile.

Conversely, for the stated profile use the three-point table in
Theorem~\ref{weights:main}, with parameter $u=1/(2z)$. For
masses $\alpha,\beta,\gamma$ its mass slack multiplied by four is
$(\gamma-u(\alpha+\beta))^2+(1-u^2)(\alpha-\beta)^2$.
The triangle inequalities hold and each quadruple repeats a site.
The weighted sum of distances is
\[
 (W-2b)(1-u^2)+b(1+u)=W-b+\frac{b^2}{4(W-2b)}.
\]
Each cut omits at least one edge from each packed cycle. By the
capacity constraints, the weight outside the cut is at least $b$.
The cut between $B$ and $A\cup S$ leaves out exactly weight $b$,
so $\operatorname{MaxCut}(G,w)=W-b$.
\end{proof}

\begin{cor}\label{weights:mixed-sharp}
For every real $h>3$, $b>0$, and every odd length $m>2h-3$,
there is a connected example with $W/b=h$ that attains the bound of
Theorem~\ref{weights:main}. Attaining packing weight $b$ requires a
cycle of length $m$.
\end{cor}

\begin{proof}
Take a triangle and a cycle of length $m$ with one common vertex.
Assign weight $b(m-h)/(m-3)$ to the triangle and to each of its edges,
and assign weight $b(h-3)/(m-3)$ to the other cycle and to each of
its edges. Since $m>2h-3>h>3$, both weights are positive.
They sum to $b$, and the total edge weight is $W=bh$.
Place the common vertex in $S$ and alternate the remaining vertices
on each cycle between $A,B$. Each cycle contributes one edge to each
of $AS$ and $BS$, so the weight profile is $(W-2b,b,b)$ and equality
holds. The two cycles are the only simple cycles of the graph, and
the capacity of each is less than $b$.
\end{proof}

\section{Comparing a triangle with an odd cycle}\label{wc:section}

\begin{lem}\label{wc:steps}
Let $n=2l+1\ge3$, and let $E_r$ denote the pairs of positions
$\{u,u+r\}$ modulo $n$. For $q_u\in[0,1]$ and $s_+=\max(s,0)$,
\begin{equation}\label{wc:step-bound}
 \sum_{\{u,v\}\in E_2}(q_u+q_v-1)_+
 -\sum_{\{u,v\}\in E_1}(q_u+q_v-1)_+\le l-1.
\end{equation}
\end{lem}

\begin{proof}
Set $h_u=q_u-1/2$. In the expansion
$(h_u+h_v)_+=(h_u+h_v+|h_u+h_v|)/2$, the linear terms cancel
in the difference of the sums because both graphs have degree 2.
In the expansion of $|h_u+h_v|$, the terms $|h_u|+|h_v|$ cancel as
well. For a pair of opposite signs, we are left to subtract
$2\min(|h_u|,|h_v|)$. For $0<t\le1/2$, give each position with
$|h_u|\ge t$ the sign of $h_u$ and leave the other positions unsigned.
Let $N_r(t)$ count the pairs in $E_r$ of opposite signs.
The left-hand side of \eqref{wc:step-bound} is
$\int_0^{1/2}(N_1(t)-N_2(t))\,dt$.

For each $t$ we have $N_1-N_2\le n-3$. It suffices to consider
$N_1>n-3$. If all positions carry signs, the number of sign changes
on the cycle is even, so $N_1=n$ is impossible. If $N_1=n-1$,
all positions carry signs, and one edge has endpoints of the same
sign. The two paths of length 2 containing that edge have endpoints
of opposite signs. Hence $N_2\ge2$. If $N_1=n-2$, exactly one
position is unsigned. If all positions carried signs, $N_1$ would
be even, and two unsigned positions exclude at least three edges.
The remaining positions form a path with alternating signs.
It has an even number of positions and its endpoints form a pair
in $E_2$, so $N_2\ge1$. Integration gives $(n-3)/2=l-1$.
\end{proof}

For a pseudometric $d$ of diameter $D>0$, write $p=d/D$ for its rescaling.
The following lemma also applies when the diameter is less than 1.

\begin{lem}\label{weights:cross}
Let $p$ be a Ptolemaic pseudometric of diameter at most 1.
The triangle $T$ has positions $a_0,a_1,a_2$ and sides
$p_{a_ja_k}=1-\eta_i$ for $\{i,j,k\}=\{0,1,2\}$.
The cycle $C$ has $n=2l+1\ge3$ positions $b_u$. Positions may
represent the same point. Let $X,Y$ denote the perimeters of $T,C$
in the scale $p$. If
\[
 x=3-X,\qquad y=n-Y,\qquad
 0\le y\le x\le\tfrac23,\qquad \eta_i\le\tfrac25\quad(i=0,1,2),
\]
then
\begin{equation}\label{wc:goal}
 F=\sum_{i,u}p_{a_ib_u}-lX-Y+l-1\ge0.
\end{equation}
\end{lem}

\paragraph{Sharpness for every odd length.}
Take three sites $A,B,S$ with $p_{AB}=1$, $p_{AS}=1-u$,
$p_{BS}=1-v$, where $0\le u,v\le2/5$ and $u+v\le2/3$.
These distances satisfy the triangle inequalities and Ptolemy's
inequality. Use $A,B,S$ for the triangle and the list $(A,B)^l,S$
for the cycle. Then $x=y=u+v$ and
\[
 X=3-x,\quad Y=2l+1-x,\quad
 \sum_{i,j}p_{a_ib_j}=l(4-x)+2-x .
\]
Substitution gives $F=0$, including at $l=1$. This family explains
why the argument below must retain a non-strict inequality.
Other equality cases may exist.

\begin{proof}
We start with a sum of Ptolemy inequalities.
Let $E=E_1$ denote the edges of $C$. All position indices are cyclic.
For $\{u,v\}\in E$ write
\[
 \tau_{uv}=1-p_{b_ub_v},\qquad
 c_i(u)=1-p_{a_ib_u},\qquad U=\sum_{i,u}c_i(u).
\]
For any column $f=(f_0,f_1,f_2)$ of distances from the triangle,
define
\[
 w_i(f)=1-f_j-f_k,\qquad z_i(f)=(-w_i(f)-\eta_i)_+,
 \qquad \{i,j,k\}=\{0,1,2\}.
\]
Write $w_i(u)$ and $z_i(u)$ when the column has coordinates $p_{a_ib_u}$.
The triangle inequality gives $w_i(u)\le\eta_i$.

On a fixed edge let $f_i=p_{a_ib_u}$, $g_i=p_{a_ib_v}$,
$\tau=\tau_{uv}$ and $d'=1-\tau$. The slack from the three
Ptolemy inequalities for the triangle sides and this edge is
\[
 S_{uv}=\sum_{i\ne j} f_i g_j-Xd'\ge0.
\]
Let $C_* = \sum_i(c_i(u)+c_i(v))$ and
$Q_{uv}=\sum_{i\ne j}c_i(u)c_j(v)$. Expanding the products gives
$Xd'+S_{uv}=6-2C_*+Q_{uv}$. Summing over $E$, with
$Q=\sum_{\{u,v\}\in E}Q_{uv}$, gives
\[
 XY+\sum_{\{u,v\}\in E} S_{uv}=6n-4U+Q.
\]
Group the terms of $Q$ by each of the two factors. This gives
\[
 \begin{aligned}
 2Q
 &=\sum_{i,u} c_i(u)
     \sum_{v\in\{u-1,u+1\}}\sum_{j\ne i}c_j(v)\\
 &=2U+2\sum_i B_i,\qquad
 B_i=\frac12\sum_u c_i(u)\bigl(w_i(u-1)+w_i(u+1)\bigr).
 \end{aligned}
\]
Since $F=n+lx+y-U$, substituting $XY=(3-x)(n-y)$ and
$Q=U+\sum_i B_i$ gives
\begin{equation}\label{wc:identity}
 3F=(l-1)x+xy+\sum_{\{u,v\}\in E}S_{uv}-\sum_i B_i.
\end{equation}

\paragraph{Truncation with the subtracted terms retained.}
For $\eta_i>0$ set $q_u=(\eta_i+w_i(u))_+/(2\eta_i)$.
Then $0\le q_u\le1$ and $w_i(u)=2\eta_i q_u-\eta_i-z_i(u)$.
Moreover, for every pair of positions,
\[
 2\eta_i(q_u+q_v-1)_+=(w_i(u)+w_i(v))_+.
\]
If both values of $w_i$ are at least $-\eta_i$, this follows
by substitution. Otherwise, truncating to $-\eta_i$ still leaves a
non-positive sum, since the other term is at most $\eta_i$.
Substitute the expression for $w_i$ into $2B_i$. Use $0\le c_i(u)\le1$
to bound $2\eta_i c_i(u)(q_{u-1}+q_{u+1}-1)$ above by
$2\eta_i(q_{u-1}+q_{u+1}-1)_+$. The pairs $\{u-1,u+1\}$
run through $E_2$. Lemma~\ref{wc:steps} gives
\begin{equation}\label{wc:cut}
 \begin{aligned}
 2B_i\le {}&2(l-1)\eta_i+\sum_{\{u,v\}\in E}
 \bigl[(w_i(u)+w_i(v))_+\\
 &\hspace{35mm}{}-c_i(u)z_i(v)-c_i(v)z_i(u)\bigr].
 \end{aligned}
\end{equation}
For $\eta_i=0$ equality holds here, since $w_i(u)\le0$
and $z_i(u)=-w_i(u)$.

\paragraph{Constraints on an edge and its neighbours.}
For each edge define
\[
 P_i=f_i+g_i-d',\qquad P_{uv}=\sum_i P_i,\qquad
 G_{uv}=P_{uv}-1+x-\tau.
\]
The triangle inequality gives $P_i\ge0$ and $c_i(u)+c_i(v)\le1+\tau$.
Grouping $Q_{uv}$ by both factors and using
$\sum_{j\ne i}c_j(u)\le1+\eta_i$ gives
\[
 2Q_{uv}\le C_*+\sum_i\eta_i(c_i(u)+c_i(v))
 \le C_*+x(1+\tau).
\]
Hence $Xd'+S_{uv}\le6-\tfrac32 C_*+\tfrac12x(1+\tau)$.
Since $G_{uv}=2+x+2\tau-C_*$ and $X=3-x$, we have
\begin{equation}\label{wc:edge-bound}
 3G_{uv}\ge x\tau+2S_{uv}\ge x\tau.
\end{equation}
Each position belongs to two edges. Thus the sum of $C_*$ over $E$
is $2U$, and by the definition of the perimeter the sum of $\tau_{uv}$
is $y$. This gives $\sum_{\{u,v\}\in E}G_{uv}=2F+x$.
Suppose $F<0$. Then $0\le G_{uv}<x$ and $0\le\tau\le x$.
On three consecutive edges the sum of $P_{uv}$ is less than
$x+3(1-x)+y\le3-x=X$.

For a column $f$, set $W(f)=\sum_i f_i(w_i(f))_+$.
On the neighbouring edge at $b_u$, denote the other column by $(h_i)$
and the edge defect by $\rho$. Let $q_i=1-h_i$.
The triangle inequality gives $0\le q_i\le f_i+\rho$. The sum
of the three Ptolemy inequalities for this edge is
\[
 \sum_i (1-w_i(f))q_i\le2\sum_i f_i-X+X\rho.
\]
For each $i$ we have $w_i(f)q_i\le(w_i(f))_+(f_i+\rho)$, and
the sum of $(w_i(f))_+$ is at most $x=\sum_i\eta_i$. Thus
\[
 \sum_i q_i\le2\sum_i f_i-X+3\rho+W(f).
\]
The value of $P$ on this edge is $\sum_i f_i-\sum_i q_i+3\rho$,
giving the lower bound $X-\sum_i f_i-W(f)$.
On the other side we obtain $X-\sum_i g_i-W(g)$.
Add $P_{uv}=\sum_i(f_i+g_i)-3+3\tau$ to the two bounds and use the
upper bound $X$ on the sum over three edges. This gives
\begin{equation}\label{wc:neighbours}
 3\tau<x+W(f)+W(g).
\end{equation}

\paragraph{The local inequality.}
Let $L_i=w_i(f)+w_i(g)=2\tau-P_j-P_k$, where
$\{i,j,k\}=\{0,1,2\}$. We show that
\begin{equation}\label{wc:local}
 \begin{aligned}
 \sum_i (L_i)_+\le {}&2x\tau+2S_{uv}\\
 &{}+\sum_i\bigl[(1-g_i)z_i(f)+(1-f_i)z_i(g)\bigr].
 \end{aligned}
\end{equation}
If all $L_i\le0$, the claim follows from the non-negativity of
the right-hand side. For the other cases, we use the integer
certificate described below. It consists of polynomial identities
for 216 cases covering all data that satisfy the constraints so far.

\emph{Coverage.}
Order the triangle positions so that $P_0\ge P_1\ge P_2$, and hence
$L_0\ge L_1\ge L_2$. Let $m\in\{1,2,3\}$ count the positive $L_i$.
For $i<m$ require $L_i\ge0$ and choose the signs of the pair
$(w_i(f),w_i(g))$ from $(++),(+-),(-+)$. For $i\ge m$ require
$L_i\le0$ and choose the signs from $(--),(+-),(-+)$.
Each sign allows zero. After exchanging the endpoints of the edge
if needed, for $m=1$ we have $V=3(f_2-f_1+g_1-g_2)\ge0$, and for
$m=2,3$ we have $g_0\ge f_0$. Since $V\le6$, for $m=1$ add the constraint
$h\le V\le h+1$ for $h=0,\ldots,5$. The exchange preserves all $P_i$.
In total this gives $162+27+27=216$ cases.

\emph{Linear forms.}
The first list contains forms that are non-negative in the given case.
After the constant 1, list pairs $e,1-e$ for the ten distances $e$
on the five positions $a_0,a_1,a_2,b_u,b_v$. Take the triangle
sides first, in lexicographic order of the pairs, followed by
$f_0,g_0,f_1,g_1,f_2,g_2,d'$.
For each triple of positions, also in lexicographic order, append
$a+b-c$, $a+c-b$, $b+c-a$, where $a,b,c$ are the distances for
the first and second positions, the second and third positions,
and the first and third positions, respectively. The next forms are
\[
 G_{uv},\quad x-G_{uv},\quad 2-3x,\quad x-\tau,\quad
 2-5\eta_0,\quad 2-5\eta_1,\quad 2-5\eta_2.
\]
Then enter $P_0-P_1,P_1-P_2$ and $V-h,h+1-V$
for $m=1$, or $g_0-f_0$ for $m=2,3$.
For each $i=0,1,2$ in order, append $w_i(f),w_i(g),L_i$,
each with the sign fixed in the given case.
Every product of two forms on the first list is non-negative.

\emph{Forms of degree at most two.}
For each quadruple of positions in lexicographic order, multiply
the distances on the three pairs of disjoint edges.
Writing $a,b,c$ for these products in the order
$(12,34),(13,24),(14,23)$ within the quadruple, enter
$a+b-c$, $a+c-b$, $b+c-a$ on the second list. This gives 15
Ptolemy slacks. Next enter $3G_{uv}-x\tau$, which is non-negative
by \eqref{wc:edge-bound}. For each $i=0,1,2$ in order, first
for side $f$ and then for side $g$, introduce the symbols
\[
 Z_i^f=(1-g_i)z_i(f),\qquad Z_i^g=(1-f_i)z_i(g).
\]
Enter two rows on the list for each side.
For $f$ they are $Z_i^f$ and $Z_i^f+(1-g_i)(w_i(f)+\eta_i)$.
For $g$, exchange $f$ and $g$. Non-negativity follows from the
definition of the positive part and the distance bounds. The last row
is $x+W(f)+W(g)-3\tau$ from \eqref{wc:neighbours}. Each sum $W$
retains only the terms $f_i w_i(f)$ or $g_i w_i(g)$ with positive
sign in the given case.

\emph{Identities.}
Let $\Phi$ denote the right-hand side of \eqref{wc:local} minus
the left-hand side, with $\sum_{i<m}L_i$ in place of $\sum_i(L_i)_+$.
The data file is \path{paper/v4.0/data/072-dowolne-wagi/certyfikat.json}.
The cases appear in increasing order of $m$, then in the sign-list
order given above. The signs for $i=2$ change fastest, and those for
$i=0$ slowest. For each triple of signs at $m=1$, the values of $h$
increase from 0 to 5.
Each case has a positive integer denominator $d_0$ and a list of
triples $(i,j,k)$ with $k>0$. For $i=-1$, the triple selects
$k$ times row $j$ of the second list. For $i\ge0$, it selects
$k$ times the product of rows $i,j$ of the first list.
Rows are numbered from zero. The sum of the selected terms is
identically $d_0\Phi$. The script \texttt{sprawdz.py} in the same
directory checks each identity using integer arithmetic. It compares
the constant coefficients, the coefficients of monomials of degree 1
and 2 in $\eta_0,\eta_1,\eta_2,\tau,f_0,f_1,f_2,g_0,g_1,g_2$,
and the coefficients of the six symbols $Z$, treated as independent.
All 14\,796 terms are non-negative in their respective cases.
Substituting the values of $Z$ proves \eqref{wc:local}.

\paragraph{Conclusion.}
Sum \eqref{wc:cut} over $i$ and apply \eqref{wc:local}
on each edge. Since $\sum_i\eta_i=x$ and
$\sum_{\{u,v\}\in E}\tau_{uv}=y$, we obtain
\[
 \sum_i B_i\le(l-1)x+xy+\sum_{\{u,v\}\in E}S_{uv}.
\]
Together with \eqref{wc:identity}, this gives $F\ge0$,
contrary to the assumption.
\end{proof}

\section{Analytic proof of the local inequality}\label{wc:analytic}

We retain the notation of Section~\ref{wc:section}. First we prove
two estimates needed when exactly one sum $L_i=w_i(f)+w_i(g)$ is positive.

\begin{lem}\label{wca:comparison}
Let $0<x\le2/3$, $0\le L\le4/5$ and $s=1-L/2$. If
\begin{equation}\label{wca:range}
 \begin{aligned}
  0\le\tau&\le \min\left(\frac{L}{2x},\frac{2x+L/2}{3}\right),\\
  1-x<A&\le 1+L/2-\sqrt{(1/5+L-L^2/4-6\tau/5)_+},
 \end{aligned}
\end{equation}
then
\begin{equation}\label{wca:comparison-bounds}
 \begin{aligned}
  (2-A)(A/2-1/20+L/16)&\ge s(A+x-1),\\
  (2-A)x&\ge s(A+x-1).
 \end{aligned}
\end{equation}
\end{lem}

\begin{proof}
Let $t=L/2$ and $r=1+t-A$. Then $0\le t\le2/5$ and
$0\le r<x+t$. Substituting both upper bounds on $\tau$ into
\eqref{wca:range} gives
\[
 r^2\ge\max\{U(t),V(t)\},\qquad
 \begin{cases}
  U(t)=1/5+2t-t^2-6t/(5x),\\
  V(t)=1/5+8t/5-t^2-4x/5.
 \end{cases}
\]
Substituting $A=1+t-r$, the differences between the two sides in
the successive rows of \eqref{wca:comparison-bounds} are
\[
 \begin{aligned}
  H(r)&=s(9/20-3t/8-x)+r(19/20+t/8)-r^2/2,\\
  J(r)&=(s+x)r-st.
 \end{aligned}
\]

\paragraph{Lower bounds on $r$.}
For $x\ge3/5$ we have $U(t)\ge1/5-t^2$ and
$V(t)\ge8t/5-t^2-1/3$. When $t\le1/3$, the first bound
is at least $4/45$. When $t\ge1/3$, the second increases
and is at least $4/45$. Thus $r>59/200$.

For $x\le3/5$, the function $U$ is non-increasing and $V$ increases
on $[0,2/5]$. They meet at $t_*=2x^2/(3-x)\in[0,3/10]$.
Thus $\max\{U(t),V(t)\}\ge V(t_*)$. For $u=x-7/20$ we have
\[
 \begin{aligned}
  625(3-x)^2\bigl(V(t_*)-(6/25)^2\bigr)
  ={}&\frac{12479}{1600}-\frac{96}{5}u\\
    &{}+u^2\left(\frac{9253}{2}-6000u-2500u^2\right).
 \end{aligned}
\]
On $[-7/20,1/4]$, the first two terms sum to more than $2$,
and the expression in parentheses is positive because
$6000u+2500u^2\le1500+2500(7/20)^2$. Hence $r>6/25$.

\paragraph{Checking both estimates.}
Let $r_0$ denote $6/25$ for $x\le3/5$ and $59/200$ for $x>3/5$.
It suffices to check the concave function $H$ at the endpoints
of $[r_0,x+t]$. At $r=x+t$ we have $A=1-x$.
In the first row of \eqref{wca:comparison-bounds}, the right-hand
side vanishes and the left-hand side is positive, since $1/3\le A\le1$.
At $r=r_0$, the last two terms of $H$ give at least $4r_0/5$,
since $r_0\le3/10$. Completing the square in $s=1-t$ gives
\[
 s(x-9/20+3t/8)=s(x-3/40)-3s^2/8
 \le \frac23(x-3/40)^2.
\]
For $x\le3/5$ this bound is at most
$\tfrac23(21/40)^2<\tfrac45(6/25)$, and for $x\le2/3$
it is at most $\tfrac23(71/120)^2<\tfrac45(59/200)$.
It follows that $H(r)>0$.

For $x\le1/3$, to prove $J(r)\ge0$ it suffices to show $r\ge t$.
When $t\le6/25$, this follows from the lower bound on $r$.
For $t\ge6/25$ we have
\[
 r^2\ge V(t)\ge 1/5+(8/5)(6/25)-(6/25)^2-4/15
 > (2/5)^2\ge t^2.
\]
For $x\ge1/3$ we have $s/(s+x)\le3/4$, so it suffices to show
$r\ge3t/4$. When $t\le3/10$, this follows from $r>6/25$.
On $[3/10,2/5]$,
\[
 r^2-(3t/4)^2\ge 8t/5-25t^2/16-1/3>0.
\]
The last polynomial is concave and has positive endpoint values
$29/4800$ and $17/300$. This proves $J(r)\ge0$ and completes the proof.
\end{proof}

\begin{thm}\label{wca:local}
Under the assumptions and in the notation of Lemma~\ref{weights:cross},
fix an edge $\{u,v\}$ satisfying $G_{uv}\ge0$ and \eqref{wc:neighbours}.
Then
\begin{equation}\label{wca:local-bound}
 \sum_i (L_i)_+\le 2x\tau+
 \sum_i\bigl[(1-g_i)z_i(f)+(1-f_i)z_i(g)\bigr].
\end{equation}
\end{thm}

\begin{proof}
Write $F_i=f_i+g_i$. We have $F_i=d'+P_i\ge d'$ and
$L_i=2-F_j-F_k=2\tau-P_j-P_k$, where $\{i,j,k\}=\{0,1,2\}$.
By \eqref{wc:neighbours} we have $x>0$, since for $x=0$ we would
have $\eta_i=0$ for every $i$ and $W(f)=W(g)=0$.
Moreover,
\begin{equation}\label{wca:positive-bound}
 3\tau<x+W(f)+W(g)\le
 \min\left(x+\sum_i\eta_i F_i,\ 2x+\tfrac12\sum_i(L_i)_+\right).
\end{equation}
The first estimate follows from $(w_i(f))_+\le\eta_i$
and $(w_i(g))_+\le\eta_i$. The second uses $f_i,g_i\le1$ and
the inequality $(w_i(f))_++(w_i(g))_+\le\eta_i+(L_i)_+/2$.
If both values of $w_i$ are positive, their sum is $L_i\le2\eta_i$.
Otherwise at most one term is positive, and it is at most $\eta_i$.

If no $L_i$ is positive, the claim follows from non-negativity of
the right-hand side. If at least two $L_i$ are positive, each $F_i$
occurs in some pair of sum less than $2$. The other member of the
pair is at least $d'$, so $F_i<1+\tau$ for every $i$.
Then \eqref{wca:positive-bound} gives
\begin{equation}\label{wca:tau-bound}
 \tau<\frac{2x}{3-x}\le\frac47.
\end{equation}

\paragraph{Three positive terms.}
When $x\le1/3$, from $G_{uv}\ge0$ and $\tau\le x$ we have
$P_{uv}\ge1-x+\tau\ge3\tau$, so $\sum_iL_i=6\tau-2P_{uv}\le0$.
This leaves $x>1/3$. Suppose $\sum_i L_i>2x\tau$. Write $D_i=f_i-g_i$.
The triangle inequality gives $f_j+f_k,g_j+g_k\ge1-\eta_i$,
so $|D_j+D_k|\le2\eta_i-L_i$. Since $2D_i$ is the sum of two
such pairs minus the third, we have $|D_i|\le x-\sum_iL_i/2<xd'$.
Thus $\sum_{i<j}D_iD_j\ge-x^2(d')^2$.
The expression on the left is linear in each variable separately,
so its minimum on $[-xd',xd']^3$ is attained at a vertex.
Its vertex values are $3x^2(d')^2$ or $-x^2(d')^2$.

Let $\overline F=\sum_iF_i/3$ and $V=\sum_i(F_i-\overline F)^2$.
From $\sum_iL_i=6-2\sum_i F_i>2x\tau$ we have $3\overline F<3-x\tau$.
The sum of the three Ptolemy inequalities gives
\[
 2(3-x)d'\le\sum_{i<j}(F_iF_j-D_iD_j)
 \le 3\overline F^2-V/2+x^2(d')^2.
\]
We obtain
\[
 \begin{aligned}
  V/2
  &\le (3-x\tau)^2/3+x^2(1-\tau)^2-2(3-x)(1-\tau)\\
  &\le B(\tau)=-11/9+22\tau/9+16\tau^2/27.
 \end{aligned}
\]
The expression on the first line is convex in $x$.
The difference between its values at $x=2/3$ and $x=1/3$ is
$(3-6\tau+4\tau^2/3)/3\ge0$. Indeed, the numerator decreases
on $[0,4/7]$ and is $1/147$ at $4/7$.
The value at $x=2/3$ gives $B(\tau)$.

We have $\sum_i\eta_iF_i=x\overline F+
\sum_i(\eta_i-x/3)(F_i-\overline F)$ and
$\sum_i(\eta_i-x/3)^2\le 2x/5-x^2/3\le3/25$.
By the Cauchy--Schwarz inequality and \eqref{wca:positive-bound},
\[
 3\tau<x(2-x\tau/3)+\sqrt{3V/25}
 \le4/3-4\tau/27+\sqrt{6B(\tau)/25}.
\]
For the second estimate, we used that $x(2-x\tau/3)$ increases in
$x$ for $0\le x\le2/3$ and $0\le\tau\le4/7$.
Since $B(\tau)\ge0$, $B$ increases for $\tau\ge0$ and $B(4/9)<0$,
we have $\tau>4/9$. Hence $85\tau/27-4/3>0$.
However, the polynomial $(85\tau/27-4/3)^2-6B(\tau)/25$
has positive coefficient of $\tau^2$ and discriminant
$-350056/1366875<0$. It is therefore positive, contrary to the
strict inequality above. Thus $\sum_iL_i\le2x\tau$.

\paragraph{Two positive terms.}
Let $L_0,L_1>0$, $L_2\le0$. Suppose $L_0+L_1>2x\tau$.
Write $b=P_2$, $Z=-L_2$ and $a=1-x$. Then
\begin{equation}\label{wca:two-range}
 F_2=d'+b,\qquad F_0+F_1=2+Z,\qquad Z+2b<2a\tau.
\end{equation}
Set $s=f_0+f_1-1$, $t=g_0+g_1-1$. We have $s+t=Z$ and
$s,t\ge-\eta_2$, so $|s-t|\le Z+2\eta_2$.
Summing the Ptolemy inequalities for sides $a_0a_2$, $a_1a_2$
and using $|f_2-g_2|\le d'$ gives
\[
 \begin{aligned}
  (1+a+\eta_2)d'
  &\le d'+b+g_2s+f_2t\\
  &\le d'+b+(d'+b)Z/2+d'(Z+2\eta_2)/2.
 \end{aligned}
\]
Hence $ad'\le b+(d'+b/2)Z$. Substituting the bound on $Z$
from \eqref{wca:two-range} and dividing by $a>0$ gives
\begin{equation}\label{wca:two-condition}
 (1-\tau)(1-2\tau)<b\left(\tau-\frac{1-2\tau+b}{a}\right).
\end{equation}
For $x\le1/2$, \eqref{wca:tau-bound} gives $\tau<2/5$.
The left-hand side of \eqref{wca:two-condition} is greater than
$3/25$. Since $a\le1$ and $1-2\tau>0$, the right-hand side is
at most $b(2/5-b)\le1/25$.

For $x\ge1/2$, order the first two indices so that $F_0\ge F_1$.
From $L_1>0$ we have $F_0<1+\tau-b$, and $F_0+F_1=2+Z$ then gives
$F_1>F_2$. In the sum $\sum_i\eta_i F_i$ we may therefore move
all weight to $F_0,F_1$ and assign weight $2/5$ to $F_0$.
The remaining weight $x-2/5$ lies in $[0,2/5]$.
Using \eqref{wca:positive-bound} and \eqref{wca:two-range}, we have
\[
 \begin{aligned}
  3\tau
  &< x+(2/5)(1+\tau-b)+(x-2/5)(1+Z-\tau+b)\\
  &\le x\bigl(2-b+(9/5-2x)\tau\bigr)\\
  &\le (2/3)(2-b+7\tau/15).
 \end{aligned}
\]
In the first line the coefficient of $F_0$ after substituting
$F_1=2+Z-F_0$ is $4/5-x>0$. In the last line we used monotonicity
in $x$ for fixed $b,\tau$. The derivative $2-b+(9/5-4x)\tau$
is positive, since $b<\tau\le4/7$ and $x\le2/3$. Thus
$\tau<T=(60-30b)/121<1/2$.

Since $a\le1/2$ and $1-2\tau+b>0$, \eqref{wca:two-condition}
implies $\Psi(\tau)<0$, where
\[
 \Psi(u)=(1-u)(1-2u)-b\bigl(u-2(1-2u+b)\bigr).
\]
On $[\tau,T]$ the derivative $\Psi'(u)=4u-3-5b$ is negative,
since $u<1/2$ and $b\ge0$. Thus $\Psi(T)<\Psi(\tau)<0$.
Yet
\[
 \Psi(T)=\frac{49232b^2-3328b+61}{14641}>0,
\]
since the numerator has discriminant $-937024$.
This rules out $L_0+L_1>2x\tau$.

\paragraph{One positive term.}
Let $L=L_2>0$, $L_0,L_1\le0$. After exchanging indices $0$ and $1$
if needed, assume $f_0+g_1\le f_1+g_0$. Write
\[
 m_0=f_0,\quad m_1=g_1,\quad a=1-f_1,\quad b=1-g_0,\qquad
 A=a+b,\quad M=m_0+m_1,\quad\delta=\eta_2.
\]
We have $L=A-M$ and $M\le2-A$, so $A\le1+L/2$.
Let $h=2\delta-L$, $e=2\tau-L$ and $s=1-L/2$.
From $w_2(f),w_2(g)\le\delta$ and $L=2\tau-P_0-P_1$ we get $h,e\ge0$.

From the right-hand side of \eqref{wca:local-bound} it suffices to
take $2x\tau$ and $K=bz_0(f)+az_1(g)$. The triangle inequality gives
$f_2+m_0\ge1-\eta_1$ and $g_2+m_1\ge1-\eta_0$. By the definition
of $z_i$ and these estimates,
\begin{equation}\label{wca:one-reserve}
 \begin{aligned}
  K &\ge b(1-a-m_0-\eta_0-\eta_1)
           +a(1-b-m_1-\eta_0-\eta_1)\\
    &=(1-x)A-AM+(a-b)^2+a(m_0-a+\delta)+b(m_1-b+\delta).
 \end{aligned}
\end{equation}
The numbers $m_0-a+\delta$ and $m_1-b+\delta$ are non-negative
by the triangle inequality for side $a_0a_1$, and they sum to $h$.
When $A\le1-x$, all three last terms in \eqref{wca:one-reserve}
are non-negative. As $M\ge0$, we obtain $K\ge(1-x)(A-M)=(1-x)L$
directly. The bound $L\le2\tau$ gives $K+2x\tau\ge L$.

Now assume $A>1-x$. Bound the last three terms of
\eqref{wca:one-reserve} below by
\[
 (a-b)^2 + h\,\min(a,b)
 = (a-b)^2+Ah/2-|a-b|h/2
 \ge h(A/2-h/16).
\]
The Ptolemy inequality for side $a_0a_1$ gives
\[
 (1-\delta)d'\le f_0g_1+f_1g_0
 \le \bigl(M^2+(2-A)^2\bigr)/4.
\]
Since $M+2-A=2s$, $2\delta=h+L$ and $2\tau=e+L$,
substituting these expressions gives
\begin{equation}\label{wca:one-product}
 (2-A)M\le 2s^2-2(1-\delta)d'=d'h+se.
\end{equation}
Write $r=1+L/2-A\ge0$, so $M=s-r$ and $2-A=s+r$.
The same Ptolemy estimate gives
\[
 r^2\ge 2(1-\delta)d'-s^2
 \ge 1/5+L-L^2/4-6\tau/5,
\]
where we used $\delta\le2/5$. If $L\le2x\tau$, the claim follows
from $K\ge0$. Otherwise $\tau<L/(2x)$. Also $3\tau<2x+L/2$
by \eqref{wca:positive-bound}. We have $L\le2\delta\le4/5$,
so \eqref{wca:range} holds.

Since $h\le4/5-L$ and $d'\le s$, multiplying the first row
of \eqref{wca:comparison-bounds} by $h$ and the second by $e$ gives
\[
 (2-A)\bigl(h(A/2-h/16)+xe\bigr)
 \ge (A+x-1)(d'h+se)
 \ge (A+x-1)(2-A)M.
\]
The last estimate follows from \eqref{wca:one-product} and $A+x-1>0$.
Divide by $2-A>0$, substitute into \eqref{wca:one-reserve}, and use
$2\tau=e+L$ to obtain
\[
 K+2x\tau\ge (1-x)A-AM+(A+x-1)M+xL=L.
\]
This proves \eqref{wca:local-bound}.
\end{proof}

\begin{cor}\label{wca:cross}
Under the assumptions of Lemma~\ref{weights:cross}, \eqref{wc:goal} holds.
\end{cor}

\begin{proof}
Suppose $F<0$. On each edge the conditions of Theorem~\ref{wca:local}
follow from \eqref{wc:edge-bound} and \eqref{wc:neighbours}.
Sum \eqref{wc:cut} over $i$ and apply \eqref{wca:local-bound}.
The terms involving $z_i$ cancel on each edge. Using
$\sum_i\eta_i=x$ and $\sum_{\{u,v\}\in E}\tau_{uv}=y$ gives
$\sum_i B_i\le(l-1)x+xy$. Together with \eqref{wc:identity}
and $S_{uv}\ge0$, this gives $F\ge0$, contrary to the assumption.
\end{proof}

\section{An application to even cycles}\label{weights:even}
Let $G$ be a finite simple graph with a fixed decomposition
$\mathcal C$ of its edges into $t\ge1$ cycles of even lengths
$n_1,\ldots,n_t\ge4$. The cycles may share vertices.
Write $\kP(G)$ for the value with unit edge weights.

A block is a subfamily $I\subseteq\mathcal C$ whose union is
non-bipartite. A fractional packing assigns weights
$w_I\ge0$ to blocks with $\sum_{I\ni C}w_I\le1$ for every $C\in\mathcal C$.
The packing weight $\nu=\sum_I w_I$ is at most $t/2$.
Write $\nu(\mathcal C)$ for the maximum packing weight.

\begin{thm}\label{even:main}
With $W=\sum_{j=1}^t n_j$, every packing satisfies
\begin{equation}\label{even:goal}
 \kP(G)\le W-2\nu+\frac{\nu^2}{W-4\nu}.
\end{equation}
When $\nu=0$, equality is equivalent to bipartiteness.
When $\nu>0$, equality holds if and only if there is a tripartition A, B, S
with profile
\begin{equation}\label{even:profile}
 (W_{AB},W_{AS},W_{BS})=(W-4\nu,2\nu,2\nu).
\end{equation}
At equality, $\nu$ is an integer and
$\operatorname{MaxCut}(G)=W-2\nu$. At equality with $\nu>0$, every optimal
array has three sites after we discard isolated vertices and identify
points at zero distance. After relabelling the classes, it satisfies
\[
 d_{AB}=1-u^2,\qquad d_{AS}=d_{BS}=(1+u)/2,\qquad
 u=\nu/(W-4\nu).
\]
For every list of even lengths $n_1,\ldots,n_t\ge4$ and every integer
$\nu\ge0$ with $2\nu\le t$, there is a connected example with equality
and $\nu(\mathcal C)=\nu$.
\end{thm}

For squares, in particular, we have
\[
 4t-\kP(G)\ge 2\nu-\frac{\nu^2}{4(t-\nu)}.
\]
For one obstruction this gives $2-1/(4t-4)$,
and for $\nu=t/2$ it gives $7\nu/4$.

\begin{proof}[Proof of Theorem~\ref{even:main}]
If $\nu=0$, the bound $d_{ij}\le1$ gives the inequality. In the bipartite
case, the array with two classes at distance 1 attains equality.
Otherwise, there is an odd cycle. At equality all its edges would
have length $1$, which contradicts Theorem~\ref{dia:high} for $s=0$.

\paragraph{Two cycles in each block.}
Let $\nu>0$. In each block of positive weight we choose a simple
odd cycle. After removing its edges, the remaining graph has even
degrees and an odd number of edges, since all cycles in the
decomposition have even lengths. The remaining graph decomposes
into simple cycles, at least one of which is odd. We choose it
as the second cycle and assign the weight of the block to both
cycles. Within each block their edges are disjoint. Thus an edge
of an original cycle $C$ receives total weight at most
$\sum_{I\ni C}w_I\le1$.

This gives a packing of odd cycles of weight $b=2\nu\le t$.
Since $W\ge4t$, we have $W/b\ge4$. Substituting $b=2\nu$
in Theorem~\ref{len:main} gives \eqref{even:goal} and all the equality
conditions, including \eqref{even:profile} and
$\operatorname{MaxCut}(G)=W-2\nu$.
In a graph of even degrees, each cut has even size. Indeed, the cut
size is the sum of the degrees on one side minus twice the number
of edges within that side. Since $W$ is also even, equality forces
$2\nu$ to be an even integer.

\paragraph{Sharpness for every list of lengths.}
Fix $\nu\in\mathbb Z_{\ge0}$ with $2\nu\le t$. Divide
$2\nu$ cycles into pairs. For a pair of lengths $n,n'$, construct paths
of lengths $1,n-1,2,n'-2$ with two common endpoints and disjoint
interiors. The first two form one cycle, and the last two form the
other. Their union is non-bipartite because the paths of lengths
$1,2$ form an odd cycle. Put the endpoints of each pair in A and B.
Colour both odd paths alternately. On each even path, put the first
internal vertex from A in S and colour the remaining vertices
alternately from B. Identify the A endpoints of all pairs and
attach $t-2\nu$ alternating cycles at that vertex alone.
When $\nu=0$, a common vertex with the cycles attached suffices.

The graph is simple and connected. Each pair contributes two edges
of type AS and two of type BS. All remaining edges are of type AB.
This gives \eqref{even:profile}. Each pair is a block, and deleting
one cycle from each pair makes the graph bipartite. Every block
must therefore contain at least one deleted cycle. The capacity
constraints give $\nu(\mathcal C)=\nu$.
\end{proof}

\paragraph{Real capacities and shared edges.}
Give each occurrence $C$ in a list of even cycles a capacity $c_C\ge0$,
with $t_*=\sum_C c_C>0$, and put $w_e=\sum_{C\ni e}c_C$.
Require the cycles within each block to be edge-disjoint and
$\sum_{I\ni C}w_I\le c_C$. Different blocks may reuse an edge.
The two odd cycles chosen in each block put load at most
$\sum_{C\ni e}\sum_{I\ni C}w_I\le w_e$ on edge $e$.
Hence $b=2\nu\le t_*$ and $W=\sum_C |C|c_C\ge4t_*$.
For $\nu>0$ the same bound~\eqref{even:goal} holds for $\kP(G,w)$
with the same equality profile~\eqref{even:profile}.
The parity argument for integrality concerns the unit decomposition only.

For a common even length $n$, take one pair from the construction
with both capacities $\nu$ and an alternating cycle of capacity
$t_*-2\nu$ at the common vertex, omitting zero capacities.
This attains the bound for all $0\le 2\nu\le t_*$. For two unit squares
in the pair the maximum is $25/4$, a loss of $7/4$ from the sum of
the two separate maxima.

\begingroup\small
\paragraph{Reproducibility and review.}
The appendices contain the full diameter argument. To check this paper
from the repository root, run both commands with Python 3.10 or later.
\begin{verbatim}
python -B paper/v4.0/check.py --paper-ii
python -B paper/v4.0/check.py --paper-ii --independent
\end{verbatim}
The alternative proof in Section~\ref{wc:analytic} replaces the 216
polynomial identities with 14\,796 terms. The fixed-diameter
checks remain necessary. In particular, the estimates for~\eqref{len:Ek}
rely on certificates 058, 065 and 066. The second command checks the
diameter estimates and the identities by separate implementations.
\path{Geometry.lean} and \path{Weights.lean} cover selected geometric
and algebraic steps.
The author checked the statements of the main theorems.
OpenAI models developed the proofs, code and drafts.
The proofs and certificates still require independent review.

\endgroup
\clearpage
\appendix
\newcommand{\FullPackingPaper}{}
\section{Odd cycles at diameter at least \texorpdfstring{$15/16$}{15/16}}
\label{dia:high-section}

Let $d$ be an admissible Ptolemaic pseudometric on a finite set of points.
For all masses $u_i\ge0$ it satisfies the mass test
\begin{equation}\label{dia:mass}
  \sum_{i<j}u_i u_j d(i,j)\le \frac14\left(\sum_i u_i\right)^2.
\end{equation}
Two equal masses give $D=\max d\le1$. Assume $D>0$ and write
$s=\sqrt{1-D}$. For an odd cycle $C$ of length $m=2k+1$, let
$Y_C$ be its perimeter and let $e=Y_C/D-(m-1)$ be its excess in
diameter units. We use the function
\begin{equation}\label{dia:Mz}
  M_z(s)=\frac{(z+1)s^2+1/(4z)}{D},\qquad
  M_z(s)-\frac{s}{1-s}=\frac{(2zs-1)^2}{4zD}.
\end{equation}

We first derive the single-cycle test.
Let $P,Q$ be a diameter pair, $S_0$ the sum of distances over all
pairs of cycle vertices, and $R_0$ the sum of distances from $P,Q$ to
the cycle vertices. By \cite[Lemma~10 and Theorem~11]{wang},
$g=R_0-Y_C-D\ge0$ and $\Phi=S_0-kY_C+k(k-1)D\ge0$.
Put unit masses on the cycle and an additional mass on each of
$P,Q$ of size $z-k$, where $z\ge k$. The mass test \eqref{dia:mass} gives
\begin{equation}\label{dia:cycle-mass}
  z\bigl(Y_C+(z+2-m)D\bigr)+\Phi+(z-k)g\le (z+1/2)^2.
\end{equation}
In particular, $e\le M_z(s)$ if $z\ge k$.
In each test we add the masses assigned to the same point.

\begin{thm}\label{dia:high}
If $0\le s\le1/4$, every odd cycle satisfies
\[
  e\le H=\frac{s}{1-s},\qquad Y_C\le(m-2)D+1+s.
\]
The bound is sharp for every odd length and every $s$ in this interval.
\end{thm}

\begin{proof}
Three sites at distances $D,(1+s)/2,(1+s)/2$ are admissible.
The triangle inequalities hold, and every quadruple repeats a point.
For masses $a,b,c$, with $a,b$ at the diameter pair, the slack in \eqref{dia:mass}
multiplied by $4$ is $(c-s(a+b))^2+D(a-b)^2$. Place one
cycle vertex at the third site and alternate the others between
the diameter pair. This gives the stated perimeter.
If $s=0$, let $z$ tend to infinity in \eqref{dia:cycle-mass}.
For a triangle with $s>0$, take $z=1/(2s)$ in \eqref{dia:cycle-mass}.
We now assume $s>0$, $m\ge5$ and $e\ge H$.

\paragraph{The monochromatic edge.}
Write $p=d/D$ and choose $p_{PQ}=1$. Let $\ell_i,w_i$ be the smaller
and larger distances to $P,Q$ in the scale $p$. Set
$h_i=\ell_i+w_i-1$ and $t_i=1-w_i$, so $\ell_i=h_i+t_i$.
Colour each point by the nearer endpoint of the diameter pair.
Break all ties in favour of $P$. The three-point mass test
gives
\begin{equation}\label{dia:tri-test}
  0\le h_i,\qquad h_i^2\le4s^2\ell_iw_i,\qquad
  h_i\le\min\!\left(\frac{s}{1-s},2s\sqrt{\ell_i}\right),\qquad
  \ell_i\le (1+H)/2.
\end{equation}
Indeed, if $\ell_iw_i>0$, put masses at the nearer endpoint, farther endpoint
and $i$, proportional to $w_i(1+\ell_i-w_i),\ell_i(1+w_i-\ell_i),h_i$.
After normalising the total mass to one, the energy in the scale $p$
multiplied by $4$ is
$4\ell_iw_i/(4\ell_iw_i-h_i^2)$. When $\ell_iw_i=0$, the triangle
inequality gives $h_i=0$. Otherwise, apply \eqref{dia:mass}, then use
$w_i\le1$ and $2\sqrt{\ell_iw_i}\le1+h_i$.

Unit masses on $P,Q,i,j$ give
\begin{equation}\label{dia:four-mass}
  h_i+h_j\le 4s^2/D+1-p_{ij},\qquad
  4s^2/D=\frac{4H^2}{1+2H}\le4/15 .
\end{equation}
On a monochromatic edge, Ptolemy's inequality gives
\[
  p_{ij}\le\ell_iw_j+w_i\ell_j\le
  \frac12\left(1+\frac{h_i+h_j}{2}\right)^2.
\]
The second inequality follows from $(w_i-\ell_i)(w_j-\ell_j)\ge0$
and the arithmetic-geometric mean inequality. We show
$p_{ij}<(2+H)/3$. For $0\le H\le1/5$, it is enough to check
$(1+H)^2/2<(2+H)/3$ at the endpoints by convexity.
For $1/5\le H\le1/3$, the assumption $p_{ij}\ge(2+H)/3$ and
\eqref{dia:four-mass} would give
\[
  (2+H)/3\le\frac12\left(1+\frac{2H^2}{1+2H}+\frac{1-H}{6}\right)^2.
\]
The right-hand side is convex and is smaller than the left-hand side
at both endpoints. Thus each monochromatic edge contributes a loss
$1-p_{ij}$ greater than $(1-H)/3$. The sum of the losses on the cycle
is $1-e\le1-H$. The number of monochromatic edges is odd, so there is
exactly one, denoted by $ab$.

\paragraph{Two edges on each side.}
From now on $P$ denotes the endpoint of the diameter pair that
determines the colour of $a,b$. If necessary, interchange $P,Q$
after colouring and keep the assigned colours. Write
$X=\ell_a\ge Y=\ell_b$ and $R=X+Y-p_{ab}$.
Ptolemy's inequality gives $R\ge Yt_a+Xt_b$. Let $z=1/(2s)\ge2$.
Put masses on $P,Q,a,b$ of sizes $z-1,z,1,1$. Their energy in the scale $p$ satisfies
\begin{equation}\label{dia:base-mass}
  z(z+1)+z(h_a+h_b)-R\le (z+1/2)^2/D=z(z+1)+zH .
\end{equation}
In particular, $h_a+h_b\le H+R/z\le1/3+R/2$.

After deleting $ab$, take the first two edges $iJ,JJ'$ from each
end of the remaining path, for $i=a,b$. These are four distinct edges.
For a given $i$, write $x=\ell_i$, let $y$ be the other of $X,Y$,
and set $h=h_J$, $t=t_J$, $\xi=p_{iJ}-w_i$, $\beta=1-p_{JJ'}$.
The diameter bound and Ptolemy's inequality for a pair of different
colours give
\begin{equation}\label{dia:xi}
  \xi\le t_i,\qquad
  \xi\le xh-(w_i-x)t\le xh-[1-2x]_+t,
\end{equation}
where $[v]_+=\max(v,0)$. We use a side when
\begin{equation}\label{dia:active}
  \xi\ge\beta\quad\text{and}\quad \xi>0 .
\end{equation}
On the other sides, set $h=t=\xi=\beta=0$ in the estimates below.
Their actual contribution $\xi-\beta$ is nonpositive.
Bound the other edges by $1$. Since
$p_{ab}+w_a+w_b=2+h_a+h_b-R$, we obtain
\begin{equation}\label{dia:path}
  e\le h_a+h_b-R+\sum_{i=a,b}(\xi_i-\beta_i).
\end{equation}
By \eqref{dia:base-mass}, $t_a+t_b\ge[X+Y-1/3-R/2]_+$.
Then $R\ge Y(t_a+t_b)+(X-Y)t_b$, $t_b\ge\xi_b$ and
$[v-b]_+\ge[v]_+-b$ for $b\ge0$ give
\begin{equation}\label{dia:R-high}
  NR\ge Y[X+Y-1/3]_++(X-Y)\xi_b,\qquad N=1+Y/2.
\end{equation}

\paragraph{Constraints at the neighbour.}
On both sides, the triple $(h,t,\beta)$ belongs to the polyhedron
\begin{equation}\label{dia:poly-high}
\begin{gathered}
  0\le h\le1/3,\quad t\ge0,\quad 0\le\beta\le2h/3,\\
  h+3t/2\le4/15+5\beta/2,\qquad
  3t\le h+4\beta,\qquad t\le1/45+25\beta/11 .
\end{gathered}
\end{equation}
It suffices to consider a side in use. The first line follows from
\eqref{dia:tri-test}, \eqref{dia:xi} and \eqref{dia:active}.
For $L=h+t$, $h'=h_{J'}$, $t'=t_{J'}$, Ptolemy's inequality and
\eqref{dia:four-mass} give
\begin{equation}\label{dia:neighbor}
  t-\beta\le Lh'-(w_J-L)t'\le Lh',\qquad h+h'\le4/15+\beta .
\end{equation}
Since $L\le2/3$, we have $h+3t/2\le4/15+5\beta/2$.
If $L\le1/3$, then $w_J-L\ge L$ and \eqref{dia:tri-test}
gives $\ell_{J'}\ge4(h')^2$. Thus
$t-\beta\le L(h'-t')\le L(2h'-4(h')^2)\le L/4$.
If $L>1/3$, then $h+\beta\ge(1-h')L\ge2L/3$, and $\beta\le2h/3$
gives $h>2/15$. Then $h'\le4/15-h/3<1/4$ and again
$t-\beta\le L/4$. Rearranging gives $3t\le h+4\beta$.
Finally, \eqref{dia:neighbor} gives
\[
  (11/15+h)t\le h(4/15-h)+(1+L)\beta.
\]
Here $45h(4/15-h)\le11/15+h$ and $(1+L)/(11/15+h)\le25/11$,
which give the last inequality.

\paragraph{Transferring mass.}
Set $\tau=3/2$ for $X+Y\le3/4$ and $\tau=13/10$ otherwise.
On each side in use, transfer mass from $Q$ to $J$ of size $r=\tau x$.
Write $q=\tau y$ for the other side, even when it is out of use.
We have $r,q\le1$, so the total mass transferred is at most $2\le z$.
The change in energy in the scale $p$ satisfies
\begin{equation}\label{dia:energy-high}
  G\ge G_0=\sum_{i=a,b}r\bigl[
   (z-r-q)h-(r+q/2)t-(1-q/2)y(h+t)+(1+q/2)\xi\bigr].
\end{equation}
At $i=a$, let $K_{bJ}=w_b+w_J-1-p_{bJ}$. Ptolemy's inequality gives
$p_{bJ}\ge w_bw_J-y\ell_J$, so $K_{bJ}\le y\ell_J$.
The change in energy from the transfer to $J$ alone is
$r(zh+\xi-K_{bJ})-r^2\ell_J$. The same calculation applies with
$a,b$ interchanged. When both sides are in use, denote the other
neighbour by $V$. The mixed term is $-rq(\ell_J+\ell_V-p_{JV})$.
By the triangle inequality $p_{JV}\ge p_{aJ}-p_{aV}$ we have
\begin{equation}\label{dia:mixed}
  \ell_J+\ell_V-p_{JV}\le \ell_J+h_V-\xi_a-K_{aV}.
\end{equation}
Average this bound with the corresponding bound from $b$.
The coefficient of $K_{bJ}$ is $-r(1-q/2)\le0$, so we may substitute
the upper bound $y(h+t)$. Collecting terms gives \eqref{dia:energy-high}.
When only one side is in use, start with $q=0$. Increasing the formal
$q$ cannot increase the right-hand side, since \eqref{dia:xi} gives
$-2h-t+y(h+t)+\xi\le0$. The other side contributes zero.

\paragraph{Polynomial verification.}
The mass test after the transfer and \eqref{dia:path} give
\begin{equation}\label{dia:gap-high}
  z(e-H)\le z\sum_i(\xi_i-\beta_i)-(z-1)R-G.
\end{equation}
After substituting $G_0$ from \eqref{dia:energy-high}, the right-hand
side is affine in $z$ with all other data fixed. The coefficient of $z$ is
\begin{equation}\label{dia:slope}
  -R+\sum_{i=a,b}(\xi_i-\beta_i-r_i h_i^*),
\end{equation}
where $h_i^*$ denotes $h$ at the neighbour $J$ on side $i$.
The coefficient is nonpositive because $R\ge0$, $\xi_i\le x_i h_i^*$
and $r_i\ge x_i$. If $R>0$ or some side is in use, the coefficient
is negative. Indeed, on a side in use, $x_i h_i^*\ge\xi_i>0$ and $\tau>1$.

Substitute $z=2$ on the right-hand side with $G_0$, multiply by $N$
and use \eqref{dia:R-high}. On side $a$ take $M_i=0$, and on
side $b$ take $M_i=X-Y$. The coefficient of $\xi$ is
$T=N(2-r(1+q/2))-M_i$. On side $a$, we have $r,q\le1$.
On side $b$, we have $2-r(1+q/2)-(X-Y)\ge2-9Y/4-(X-Y)\ge1/2$.
Thus $T\ge0$ and we may use \eqref{dia:xi}. Write
\begin{align*}
  A&=Tx-Nr\bigl(2-r-q-(1-q/2)y\bigr),\\
  B&=Nr\bigl(r+q/2+(1-q/2)y\bigr)-T[1-2x]_+,\\
  F_i&=Ah+Bt-2N\beta.
\end{align*}
It therefore suffices to prove
\begin{equation}\label{dia:high-cert}
  F_a+F_b\le Y[X+Y-1/3]_+ .
\end{equation}

The certificate \texttt{051-srednica/sprawdz.py} checks
\eqref{dia:high-cert} by rational arithmetic. For fixed $X,Y$,
it suffices to use the nine vertices of the polyhedron
\eqref{dia:poly-high} on each side, since $F_i$ is linear in
$(h,t,\beta)$. We find the vertices by solving all systems of three
linearly independent face equations and discarding solutions outside
the polyhedron. Cut the region $0\le Y\le X\le2/3$ along $X=1/2$,
$Y=1/2$, $X+Y=1/3$ and $X+Y=3/4$. Triangulate each resulting polygon
from a common vertex. At the boundary $X+Y=3/4$ we check both
values of $\tau$ on the corresponding triangles.

On each triangle, the right-hand side of \eqref{dia:high-cert} minus
the left-hand side is a polynomial $f$ of degree at most four.
For vertices $P_1,P_2,P_3$ we use barycentric coordinates and the
homogeneous polynomial $g(u)=v^4 f(\sum_j u_jP_j/v)$, where
$v=\sum_j u_j$, and $g(0)=0$. For $\alpha\in\mathbb{N}^3$ with sum
$4$, we check
\begin{equation}\label{dia:coeff}
  \mathcal B_\alpha(f)=\sum_{0\le b\le\alpha}(-1)^{\sum_j b_j}
      \left(\prod_j\binom{\alpha_j}{b_j}\right)g(b)\ge0 .
\end{equation}
This is the finite difference of order $\alpha$ at zero, since
$\sum_j\alpha_j$ is even. Of the monomials of degree four, only
$u^\alpha$ survives, multiplied by $\prod_j\alpha_j!$. So the
coefficients of $g$ are nonnegative, giving $f\ge0$ on the whole
triangle. The calculation covers $10$ triangles, $81$ vertex pairs
and $15$ coefficients per pair. For each coefficient, the code
compares the right-hand side with the sum of the independent
maxima from sides $a,b$. Equation~\eqref{dia:gap-high} gives $e\le H$.
\end{proof}

\section{Further diameter ranges}
\label{dia:ranges-section}

\begin{thm}\label{dia:ranges}
Every odd cycle satisfies $e\le M_z(s)$ in each of the ranges below.
Each row specifies a range $z\ge z_0$ and $0\le s\le s_0$.
\[
\begin{array}{c|c}
  z_0 & s_0\\ \hline
  2 & 277/1000\\
  41/20 & 2831/10000\\
  21/10 & 287/1000
\end{array}
\]
\end{thm}

\begin{proof}
For $s\le1/4$, apply Theorem~\ref{dia:high} and \eqref{dia:Mz}.
For $s\ge1/4$, the function $M_z(s)$ is nondecreasing in $z\ge2$,
since $s^2-1/(4z^2)\ge0$. Thus in each row it suffices to take
$z=z_0$ and $1/4\le s\le s_0$. For a triangle apply
\eqref{dia:cycle-mass}. We now assume $m\ge5$ and $e>M_z(s)$.

\paragraph{The monochromatic edge and its neighbours.}
Use the notation $p,P,Q,\ell_i,w_i,h_i,t_i$ and the colouring rule
from the proof of Theorem~\ref{dia:high}. Write
\[
  \kappa=s^2/D,\qquad H=\frac{s_0}{1-s_0},\qquad U=\frac{1+H}{2},
  \qquad C=\frac{4s_0^2}{1-s_0^2},\qquad M=M_z(s_0).
\]
The three-point test gives $h_i\le H$ and $\ell_i\le U$.
For a monochromatic edge $ij$, the mass test with $2,2,1,1$ on
$P,Q,i,j$ in the scale $p$ and Ptolemy's inequality give
\[
  2(h_i+h_j)\le9\kappa+1-p_{ij},\qquad
  p_{ij}\le\tfrac12(1+(h_i+h_j)/2)^2.
\]
Let $u=(2+M_2(s))/3=(17+25\kappa)/24$. If $p_{ij}\ge u$, then
$u\le (1+(9\kappa+1-u)/4)^2/2$. The reverse strict inequality holds
at both endpoints of $1/15\le\kappa\le9/100$, which contains the
range under consideration. It holds throughout by convexity of
the square. Thus $p_{ij}<u$. Three monochromatic edges would give a loss
greater than $1-M_2(s)\ge1-M_z(s)$. Their number is odd, so there is
exactly one monochromatic edge $ab$.

Keep the notation $X,Y,R$ and the data for the two sides. We still
have $R\ge Yt_a+Xt_b$ as well as \eqref{dia:xi} and \eqref{dia:path}.
Use rule \eqref{dia:active} and set the data on the other sides to zero.
With masses $z-1,z,1,1$ on $P,Q,a,b$, the energy in the scale $p$ is
$z(z+1)+z(h_a+h_b)-R$. Its upper bound is
$(z+1/2)^2/D=z(z+1)+zM_z(s)$. Since $M_z(s)\le M$, we have
$h_a+h_b\le M+R/z$ and $t_a+t_b\ge[X+Y-M-R/z]_+$. As in
\eqref{dia:R-high}, we obtain
\begin{equation}\label{dia:R-ranges}
  NR\ge Y[X+Y-M]_++(X-Y)\xi_b,\qquad N=1+Y/z .
\end{equation}
Let $G$ be the change in energy when we transfer mass at fixed total
mass. The mass test after the transfer and \eqref{dia:path} give
\begin{equation}\label{dia:gap-ranges}
  z(e-M_z(s))\le z\sum_i(\xi_i-\beta_i)-(z-1)R-G .
\end{equation}

\paragraph{Constraints at $J$.}
Divide the range of $L=h+t$ into intervals $[l,u]$ with endpoints
\[
  0,\ \tfrac1{20},\ \tfrac2{20},\ \tfrac3{20},\ \tfrac4{20},\
  \tfrac5{20},\ \tfrac6{20},\ \tfrac13,\ \tfrac25,\ \tfrac12,\ \tfrac35,\ U .
\]
On each interval the triple $(h,t,\beta)$ satisfies
\begin{equation}\label{dia:poly-ranges}
\begin{gathered}
  0\le h\le H,\quad t\ge0,\quad 0\le\beta\le Uh,\quad l\le h+t\le u,\quad
  h+2t\le1,\quad h-t\le4s_0^2,\\
  t-\beta\le u(C+\beta-h),\qquad t-\beta\le E(h+t),\qquad
  E=\begin{cases}4s_0^2 & u\le1/3,\\ H & u>1/3.\end{cases}
\end{gathered}
\end{equation}
For a side in use, the first line follows from \eqref{dia:xi},
$\ell_J\le w_J$ and the bound
$h-t=2h-\ell_J\le 2h-h^2/(4s_0^2)\le4s_0^2$ from the three-point test.
Ptolemy's inequality and the unit mass test on $P,Q,J,J'$ give,
as in \eqref{dia:neighbor},
\[
  t-\beta\le Lh'-(w_J-L)t'\le Lh',\qquad h+h'\le C+\beta .
\]
Thus $t-\beta\le u(C+\beta-h)$ and $t-\beta\le HL$.
If $u\le1/3$, then $w_J-L\ge L$ and $t-\beta\le L(h'-t')\le4s_0^2L$.
A side out of use corresponds to the point $(0,0,0)$ of the first
polyhedron.

\paragraph{Change in energy.}
Choose $r=p_*X$, $q=o_*Y$ in $[0,1]$ and $\lambda\in[0,1]$.
At $a$, transfer mass from $Q$ to $J$ of size $r$. At $b$, transfer mass $q$
in the same way. Transfer mass only on sides in use. The total mass
transferred is at most $2\le z$. In the local formula for $b$,
interchange $r,q$ and replace $\lambda$ by $1-\lambda$. The change
in energy is at least
\begin{equation}\label{dia:energy-ranges}
  G_0=\sum_{i=a,b}r\bigl[(z-r-q)h-(r+\lambda q)t
    -(1-(1-\lambda)q)y(h+t)+(1+\lambda q)\xi\bigr].
\end{equation}
As in \eqref{dia:energy-high}, the change from the transfer at $a$ alone
is $r(zh+\xi-K_{bJ})-r^2\ell_J$. When both sides are in use, the mixed
term is $-rq(\ell_J+\ell_V-p_{JV})$. Take the weighted average of
\eqref{dia:mixed} and its version with the sides interchanged,
with weights $\lambda,1-\lambda$. If side $a$ is in use and side $b$ is out of use, introducing
the formal $q$ changes the lower bound before estimating $K_{bJ}$ by
\[
  rq[-h-\lambda t+(1-\lambda)K_{bJ}+\lambda\xi]\le0.
\]
Indeed, $K_{bJ}\le h$ by the triangle inequality and $\xi\le h$ by
\eqref{dia:xi}. The same calculation applies with the sides interchanged.
Substitute $K_{bJ}\le y(h+t)$ and the analogous bound for the other
side to obtain \eqref{dia:energy-ranges}.

\paragraph{Extra mass at endpoint $a$.}
Here $r,q,\lambda$ refer to side $a$. We may take $\alpha=0$,
or, if $u\le1/3$ and $2\alpha+q\le r$, choose $\alpha\in\{1/20,1/10,1/5\}$.
We prove
\begin{equation}\label{dia:extra}
  G\ge G_0+\alpha\left[\left(\frac{1-\alpha-q}{u}+r\right)(t-\beta)-2Y\right].
\end{equation}
If side $a$ is out of use or $t\le\beta$, the second term is
nonpositive and \eqref{dia:energy-ranges} suffices.
Otherwise, when $\alpha>0$, transfer mass from $P$ to $J'$ of size $\alpha\le z-1$. Let $R_{iJ'}=\ell_i+\ell_{J'}-p_{iJ'}$.
The change in energy from this additional transfer is
\[
  \alpha\bigl[zh'+(1-\alpha)\ell_{J'}-R_{aJ'}-R_{bJ'}
                +r(t+t'-\beta)-qK_{J'V}\bigr],
\]
where the term with $q$ is omitted when side $b$ is out of use.
The mixed terms with the transfers from $Q$ are $-\alpha rK_{J'J}$
and $-\alpha qK_{J'V}$, and $K_{J'J}=\beta-t-t'$.
The triangle inequality gives $K_{J'V}\le h'$, $R_{aJ'}\le2\ell_{J'}$
and $R_{bJ'}\le2Y$. Since $z\ge2$, the bracket is at least
\[
  (1-\alpha-q)h'-(1+\alpha-r)t'+r(t-\beta)-2Y .
\]
The condition $2\alpha+q\le r\le1$ gives
$1-\alpha-q\ge1+\alpha-r\ge0$. The constraint at $J$ for
$L\le1/3$ gives $h'-t'\ge(t-\beta)/L\ge(t-\beta)/u$.
This proves \eqref{dia:extra}.

\paragraph{Verification by rational arithmetic.}
Multiply \eqref{dia:gap-ranges} by $N$ and use \eqref{dia:R-ranges},
\eqref{dia:energy-ranges} and \eqref{dia:extra}. Set
$m_a=0$, $m_b=(z-1)(X-Y)$. At $b$ apply the interchange from
\eqref{dia:energy-ranges}. Define
\begin{align*}
  T_i&=N(z-r(1+\lambda q))-m_i,\\
  A_i&=T_i x-Nr\bigl(z-r-q-(1-(1-\lambda)q)y\bigr),\\
  B_i&=Nr\bigl(r+\lambda q+(1-(1-\lambda)q)y\bigr)-T_i[1-2x]_+,\\
  F_i&=A_i h+B_i t-Nz\beta .
\end{align*}
If $T_i\ge0$, we may apply \eqref{dia:xi} to $\xi_i$. It then
suffices to prove
\begin{equation}\label{dia:ranges-cert}
  F_a+F_b-N\alpha\left[\left(\frac{1-\alpha-q}{u}+r\right)(t-\beta)-2Y\right]
    \le (z-1)Y[X+Y-M]_+ .
\end{equation}
The data in the bracket are from side $a$.

The certificate \texttt{054-dalsza-srednica/sprawdz.py} checks
\eqref{dia:ranges-cert} throughout $0\le Y\le X\le U$.
For each pair $(z,s_0)$, cut the region along $X=1/2$, $Y=1/2$
and $X+Y=M$. Triangulate the resulting polygons to obtain six
triangles in total. On each triangle, try the following triples
$(100p_*,100o_*,2\lambda)$ in order.
\[
\begin{gathered}
  (130,140,2),\ (120,120,1),\ (110,140,2),\ (110,105,1),\ (140,140,0),\\
  (110,120,1),\ (120,140,2),\ (110,105,2),\ (140,160,0).
\end{gathered}
\]
If no triple passes the test, join the side midpoints and repeat
on the four smaller triangles. Two levels of subdivision suffice.

For each triple, $r,q$ are affine. Check their bounds at the vertices
of the triangle. Check $r-q\ge2\alpha$ for $\alpha>0$ in the same way.
The polynomials $T_i$ and the difference between the sides of
\eqref{dia:ranges-cert} have degree at most four, so use \eqref{dia:coeff}.
For each of the $15$ coefficients, subtract from the coefficient on
the right the largest coefficient of $F_b$ at the vertices of all
polyhedra \eqref{dia:poly-ranges}. For each polyhedron solve systems of
three linearly independent face equations and retain the vertices
satisfying all constraints. Then for each polyhedron on side $a$,
choose one admissible $\alpha$ that works for all its vertices and all
$15$ coefficients. Check that the reduced right-hand side is at least
the coefficient of the expression on the left with $F_b$ removed.
The vertices suffice because this expression is affine in
$(h,t,\beta)$. The calculation also checks that all coefficients of both
$T_i$ are nonnegative. It gives $42$, $45$ and $39$ final triangles,
respectively. This proves \eqref{dia:ranges-cert} and contradicts $e>M_z(s)$.
\end{proof}

\section{Extended diameter ranges}\label{len:diameter}

\begin{thm}\label{len:ranges}
Every odd cycle satisfies $e\le M_z(s)$ in the ranges below.
Each row requires $z\ge r$ and $0\le s\le s_0$.
The decimals in the table are exact.
\[
\begin{array}{c|c@{\qquad}c|c}
  r & s_0 & r & s_0 \\ \hline
  2.50 & 0.310 & 3.48 & 0.360 \\
  2.82 & 0.325 & 3.85 & 0.370 \\
  2.93 & 0.335 & 3.96 & 0.374 \\
  3.25 & 0.345 & 4 & 0.381
\end{array}
\]
\end{thm}

\begin{proof}
Theorem~\ref{dia:ranges} covers $s\le 287/1000$ for all listed values
of $r$. For larger $s$, the function $M_z(s)$ increases with $z\ge2$,
since $s^2-1/(4z^2)>0$. We check successive intervals $[s_-,s_+]$
from $287/1000$ to the upper bounds in the table. On each interval take
$z=r$ for the corresponding row. We subdivide some intervals while
keeping $z$ fixed. The successive values of $r$ form a nondecreasing
sequence, so monotonicity in $z$ gives the full ranges in the table.
Write
\[
  \kappa=\frac{s^2}{D},\quad H=\frac{s_+}{1-s_+},\quad
  U=\frac{1+H}{2},\quad C=\frac{4s_+^2}{1-s_+^2},\quad
  M_0=M_z(s_-),\quad M=M_z(s_+).
\]
The function $M_z$ increases with $s$, so $M_0\le M_z(s)\le M$.
For a triangle we apply \eqref{dia:cycle-mass}. We now assume
$m\ge5$ and $e>M_z(s)$.

\paragraph{The monochromatic edge.}
Use the scale $p=d/D$, colours and notation $P,Q,\ell_i,w_i,h_i,t_i$
from the proof of Theorem~\ref{dia:high}. On a monochromatic edge $ij$,
the mass test with $3/2,3/2,1,1$ on $P,Q,i,j$ gives the first
inequality, and Ptolemy's inequality gives the second.
\[
  \begin{gathered}
  \tfrac32(h_i+h_j)\le\tfrac{25}4\kappa+1-p_{ij},\qquad
  p_{ij}\le\tfrac12\left(1+\tfrac{h_i+h_j}{2}\right)^2
  \le f_\kappa(p_{ij}),\\
  f_\kappa(v)=\tfrac12\left(1+\frac{25\kappa/4+1-v}{3}\right)^2.
  \end{gathered}
\]
Let $v=(2+M_z(s))/3$. At both endpoints of the interval for $\kappa$,
we check $v<1$ and $f_\kappa(v)<v$. Since $v$ is affine in
$\kappa$ and $f_\kappa(v)$ is convex, the inequalities hold throughout
the interval. The function $f_\kappa$ decreases on $[0,1]$, so $p_{ij}<v$.
Three monochromatic edges would give a total loss greater than $1-M_z(s)$.
The number of such edges is odd, so there is exactly one, denoted by $ab$.

Write $X=\ell_a\ge Y=\ell_b$ and $R=X+Y-p_{ab}\ge Yt_a+Xt_b$.
On the side at endpoint $i$, take $x=\ell_i$ and let $y$ denote the
other of $X,Y$. We use the data $(h,t,\beta,\xi)$ for the edges $iJ,JJ'$
from \eqref{dia:xi} and \eqref{dia:path}. In this proof we use a side
when $\xi>\beta$. When $\xi\le\beta$, set $h=t=\beta=\xi=0$.
The actual contribution $\xi-\beta$ is then nonpositive, so
\eqref{dia:path} still holds. Each triple $(h,t,\beta)$ belongs to
the polyhedron \eqref{dia:poly-ranges} for $l\le h+t\le u$, with our
$H,U,C$ and with $s_+$ in place of $s_0$. The inequalities
\eqref{dia:R-ranges} and \eqref{dia:gap-ranges} still hold.
We also have
\begin{equation}\label{len:local}
  M_0<e\le p_{ab}=X+Y-R,\qquad
  e\le h_i+y-R+xh,\qquad \xi\le xh-(w_i-x)t .
\end{equation}
The first estimate bounds the other edges by $1$.
The second follows from \eqref{dia:path}, since on the opposite side,
at endpoint $j$, we have $\xi_j\le t_j$ and $h_j+t_j=y$.
The third is \eqref{dia:xi}.

\paragraph{Lower bounds on $w_i-x$.}
Choose one of three lower bounds $d_i$ and use $\xi\le xh-d_i t$.
The first bound is $d_i=[1-2x]_+$ as in \eqref{dia:xi}.

Write the second bound as $d_i=1-2x+A_0(x,y)-K_0(x,y)\min(H,u)$, where
\[
  A_0(x,y)=M_0-y+\frac{y(x+y-M_0)}{1+U},\qquad
  K_0(x,y)=x\left(1-\frac{y}{1+U}\right).
\]
From \eqref{len:local} and $R\ge y(x-h_i)$ we have
\begin{equation}\label{len:h-bound}
  h_i\ge M_0-y-xh+\frac{y(x+y+xh-M_0)}{1+y}
       \ge A_0(x,y)-K_0(x,y)h .
\end{equation}
For the second inequality use $x+y>M_0$ and $y\le U$.
Since $w_i-x=1-2x+h_i$, $K_0\ge0$ and $h\le\min(H,u)$, we obtain
the stated lower bound.

The third bound is $d_i=1-2x+h_*$. On a given triangle in the
parameters $X,Y$, let $x_*$ be the minimum of $x$ and $y^*$ the maximum
of $y$. Choose $P_*\in[M_0,1]$ with $f_{C/4}(P_*)\le P_*$. Since
$f_\kappa(v)$ increases with $\kappa$ for $v\in[0,1]$ and decreases
with $v$, we have $p_{ab}\le P_*$. For $W_*\le2\sqrt{2M_0}-2$ set
\[
  \delta=P_*-M_0,\qquad
  h_*=\max\left(0,W_*-y^*,\frac{x_*(1-C)-(1+x_*)\delta}{1-x_*}\right).
\]
The Ptolemaic bound for $p_{ab}>M_0$ gives $h_a+h_b\ge W_*$,
and the other endpoint has $h_j\le\ell_j=y\le y^*$. On the actual
edge $iJ$ we have $1-p_{iJ}\le p_{ab}-e\le\delta$, because the sum
of losses outside $ab$ is $p_{ab}-e$. The unit mass test on $P,Q,i,J$
gives $h_i+h_J\le C+\delta$. Ptolemy's inequality gives
\[
  x-h_i=t_i\le\delta+xh_J\le\delta+x(C+\delta-h_i),\qquad
  (1-x)h_i\ge x(1-C)-(1+x)\delta.
\]
If the numerator at $x_*$ is positive, then $1-C-\delta>0$.
The numerator then increases with $x$, and the denominator decreases
and stays positive. Thus $h_i\ge h_*$.

\paragraph{Mass transfers.}
Start with masses $z-1,z,1,1$ on $P,Q,a,b$. As in~\eqref{dia:energy-ranges},
transfer from $Q$ mass $r=p_*X$ to the neighbour $J$ on side $a$
and mass $q=o_*Y$ to the neighbour $V$ on side $b$. Transfer masses
only on the sides in use. The conditions below suffice for
\eqref{dia:energy-ranges}.
\[
  r,q\ge0,\qquad r+q\le z,\qquad 0\le\lambda\le1,\qquad
  \lambda r\le1,\qquad (1-\lambda)q\le1 .
\]
The last two inequalities give nonpositive coefficients for
$K_{aV}$ and $K_{bJ}$, so we can substitute their upper bounds.
When only one side is in use, introducing the formal mass on the
other side remains valid as in the proof of \eqref{dia:energy-ranges}.

On side $a$ we may also transfer mass $\alpha$ from $P$ to $J'$.
Choose $\alpha=0$ or a positive value satisfying
\[
  c=z-1-\alpha-q\ge0,\qquad c[1/u-2]_+\ge1+\alpha-r.
\]
Then we add the following lower bound to \eqref{dia:energy-ranges}:
\begin{equation}\label{len:G1}
  G_1=\alpha\left[(c/u+r)(t-\beta)-2Y\right].
\end{equation}
If side $a$ is in use and $t>\beta$, Ptolemy's inequality with
$L=h+t\le u$, $h'=h_{J'}$, $t'=t_{J'}$ gives
\[
  t-\beta\le L\bigl(h'-[1/u-2]_+t'\bigr).
\]
Indeed, $w_J\ge L$ and $w_J=1-t\ge1-L$, so
$w_J/L-1\ge[1/u-2]_+$. The calculation in the proof of \eqref{dia:extra},
keeping $z$ in the expression, gives an increase of at least
$\alpha[c h'-(1+\alpha-r)t'+r(t-\beta)-2Y]$.
The condition on $c$ gives $c h'-(1+\alpha-r)t'\ge c(t-\beta)/u$,
which yields \eqref{len:G1}. When $t\le\beta$ or side $a$ is out
of use, omit this transfer and use $G_1\le0$.

Also transfer mass $\gamma\ge0$ from $P$ to $a$ with
$\alpha+\gamma\le z-1$. Let $h_V$ be the variable $h$ on side $b$,
taking value zero when that side is out of use. Choose $B_*=2X-1$ or
$B_*=A_0(X,Y)-K_0(X,Y)h$ from \eqref{len:h-bound}, where $h$ is from
side $a$. The increase in energy is at least
\begin{equation}\label{len:G2}
  G_2=\gamma\bigl[zB_*-2X-Y+M_0-\gamma X+rt-qh_V-2\alpha X\bigr].
\end{equation}
With the initial masses, this transfer alone contributes
$\gamma(zh_a-X-R-\gamma X)$. We have $h_a\ge B_*$ and
$R\le X+Y-M_0$ by \eqref{len:local}. The mixed term with mass $r$ is
$\gamma r(t+\xi)\ge\gamma rt$. If we omit the transfer of $r$, then $t=0$.
The term with mass $q$ is $-\gamma qK_{aV}\ge-\gamma qh_V$ by the
triangle inequality. The cost of the mixed term with $\alpha$ is at
most $\gamma\alpha R_{aJ'}\le2\gamma\alpha X$, also by the triangle
inequality.

\paragraph{The final inequality.}
Choose one of the following triples $(N,B,m_b)$ satisfying
$(z-1)NR\ge B+m_b\xi_b$.
\[
\begin{aligned}
  &\bigl(1+Y/z,\ (z-1)Y[X+Y-M]_+,\ (z-1)(X-Y)\bigr),\\
  &\bigl(1,\ (z-1)Y(X-H),\ (z-1)X\bigr).
\end{aligned}
\]
The first follows from \eqref{dia:R-ranges}, and the second from
$t_a\ge X-H$ and $t_b\ge\xi_b$. Multiply \eqref{dia:gap-ranges} by $N$
and use $G\ge G_0+G_1+G_2$. Set $m_a=0$. On side $b$ interchange
$r,q$ and replace $\lambda$ by $1-\lambda$.
\begin{align*}
  T_i&=N(z-r(1+\lambda q))-m_i,\\
  A_i&=T_i x-Nr\bigl(z-r-q-(1-(1-\lambda)q)y\bigr),\\
  B_i&=Nr\bigl(r+\lambda q+(1-(1-\lambda)q)y\bigr)-T_i d_i,\\
  F_i&=A_i h+B_i t-Nz\beta .
\end{align*}
If $T_i\ge0$, substitute $\xi\le xh-d_i t$. It suffices to show
\begin{equation}\label{len:cert}
  F_a+F_b-N(G_1+G_2)\le B .
\end{equation}

\paragraph{Verification by rational arithmetic.}
The certificate \path{058-srednica-ogolna/sprawdz.py} uses only
fractions and integers. For each interval it checks $v<1$ and
$f_\kappa(v)<v$ at both endpoints of the interval for $\kappa$.
It finds $P_*$ by bisection and checks its defining conditions.
To compute $W_*$ it rounds $\sqrt{2M_0}$ down to seven decimal places.
It cuts the region $0\le Y\le X\le U$ along $X=1/2$, $Y=1/2$ and
$X+Y=M$, and triangulates each resulting polygon.
The entries in \texttt{ROWS} specify $z,s_+,s_-$ and the trees for
further subdivision. The symbol \texttt{-} splits a triangle into
four by joining the side midpoints. The symbol \texttt{.} ends a
branch when $X+Y\le M_0$ throughout the triangle, which rules out
\eqref{len:local}. A letter selects a set from \texttt{PARAMS}.
We check the entire tree encoding and every selected parameter.

For the polyhedra \eqref{dia:poly-ranges}, the function
\texttt{layers} determines the intervals $[l,u]$. We describe each polyhedron
by its vertices as in the proof of Theorem~\ref{dia:ranges}. With the
choices fixed, the difference between the sides of \eqref{len:cert}
is affine in the variables of both polyhedra. We check the mass
conditions and the condition on $c$ at the vertices of the parameter
triangle, since they are affine in $X,Y$. The functions $T_a,T_b$
and the difference between the sides of \eqref{len:cert} have degree
at most five in $X,Y$. We check that all $21$ Bernstein coefficients
of each polynomial are nonnegative. We use the method of
\eqref{dia:coeff} at degree five with sign $(-1)^{5-\sum_j b_j}$.
For each coefficient we subtract the largest contribution from side
$b$ from the right-hand side. On a given triangle, for each interval
on side $a$ we choose one $\alpha$ valid for all its vertices and
coefficients. The trial values are $0,1/20,1/10,1/5,3/10,2/5$.
This gives \eqref{len:cert} and contradicts $e>M_z(s)$.
\end{proof}

\section{Perimeter bounds for the remaining diameters}\label{len:small-diameter}

For $1/4<s<1/2$ and $k\ge2$ we need the strict bound
\begin{equation}\label{len:Ek}
  e<E_k(s),\qquad E_k(s)=H+(k-1)\frac{(2s-1/2)^2}{D},
  \qquad H=\frac{s}{1-s}.
\end{equation}
For $k=1$, the test \eqref{dia:cycle-mass} with parameter $a=1/(2s)$
gives $e\le H$. For $k=2$, the same test with parameter $2$ gives
\[
  e\le M_2(s)=H+\frac{(2s-1/2)^2}{2D}<E_2(s).
\]
All interval endpoints given as decimals below are exact.

\subsection{The range up to \texorpdfstring{$s=0.327$}{s = 0.327}}

For $k\ge3$, it suffices to show $e<E_3(s)$. Each row in the table
below gives $e\le M_v(s)$ for every cycle length.
\[
\begin{array}{c|c|c@{\qquad}c|c|c}
 s_- & s_+ & v & s_- & s_+ & v\\ \hline
 0.250 & 0.277  & 2     & 0.300 & 0.310 & 2.396\\
 0.277 & 0.2831 & 2.05& 0.310 & 0.320 & 2.473\\
 0.2831& 0.287  & 2.10& 0.320 & 0.325 & 2.550\\
 0.287 & 0.300  & 2.294&0.325 & 0.326 & 2.588\\
 &&&                           0.326 & 0.327 & 2.596
\end{array}
\]
Theorem~\ref{dia:ranges} covers the first three intervals.
For the next six, apply the proof of Theorem~\ref{len:ranges},
substituting $v$ for its parameter $z$. Use the first two bounds
on $w_i-x$ from \eqref{dia:xi} and \eqref{len:h-bound}, and set
$\gamma=0$ in \eqref{len:G2}. Check $v_{\rm kol}<1$ and
$f_\kappa(v_{\rm kol})<v_{\rm kol}$ for $v_{\rm kol}=(2+M_v(s))/3$
at both endpoints of each interval in $\kappa=s^2/D$. Convexity
gives the inequalities throughout the interval. The remaining
checks verify the mass conditions and nonnegativity of the
coefficients in \eqref{len:cert}. Equation~\eqref{dia:coeff} gives
the coefficients with homogenisation to degree five and sign
$(-1)^{5-\sum_j b_j}$.

The certificate \path{065-dodatkowe-przedzialy/sprawdz.py} contains
the entries in \texttt{ROWS} and parameter sets in \texttt{PARAMS}.
Each row gives $v,s_+,s_-$ and an encoding of the trees for the
triangles in $0\le Y\le X\le U$. The initial triangles are obtained
by cutting along $X=1/2$, $Y=1/2$ and $X+Y=M_v(s_+)$. The symbol
\texttt{-} splits a triangle into four by joining the side midpoints.
The symbol \texttt{.} checks $X+Y\le M_v(s_-)$ at every vertex,
which rules out \eqref{len:local}. A letter selects a lower bound
on $R$, a lower bound on $w_i-x$ and the parameters for the mass
transfers. At each leaf we check the mass conditions at the triangle
vertices. On each side we use the vertices of the polyhedra
\eqref{dia:poly-ranges} with the intervals from \texttt{layers}.
Solve all systems of three independent face equations and retain
the vertices satisfying all inequalities. For each of the $21$
coefficients, take the largest contribution from side $b$.
On side $a$, the certificate checks that for each interval there is
one $\alpha$ satisfying the condition before \eqref{len:G1} and
giving \eqref{len:cert} for all vertices and coefficients. It also
checks nonnegativity of the coefficients of $T_i$, which lets us
apply the lower bound on $w_i-x$. We traverse all branches and
check that the entire encoding is consumed. The function \texttt{check}
in \path{058-srednica-ogolna/sprawdz.py} performs the rational arithmetic.
The six additional intervals require $15$, $18$, $62$, $50$, $29$
and $32$ final triangles, respectively.

By \eqref{dia:Mz}, we have $M_v(s)-H=s^2(v-a)^2/(vD)$.
In the first interval, $M_2(s)<E_3(s)$ for $s>1/4$.
For each subsequent interval, check directly at $s=s_-$ that
$(v-a)^2<2v(2-a)^2$. For $v>2$, the ratio
$(v-a)/(2-a)=1+(v-2)/(2-a)$ decreases with $s$. Thus
$e\le M_v(s)<E_3(s)\le E_k(s)$ up to $s=0.327$.

\subsection{Seven-cycles, nine-cycles and a path of length five}

\begin{lem}\label{len:short}
The inequality $e<E_k(s)$ holds in the following cases.
\[
\begin{array}{c|c|c}
  m & k & s\\ \hline
  7 & 3 & [0.327,1)\\
  9 & 4 & [0.327,1)\\
  \text{any odd }m\ge5 & 5 & [0.360,1)
\end{array}
\]
\end{lem}

\begin{proof}
For $m=2k+1$, the inequality $e<E_k(s)$ is equivalent to
\[
  Y_C<T_k(s)=2k+(k-1)/4-(2k-3)s(1-s).
\]
For $k=3,4$, restrict the array to the cycle vertices. Its diameter
$D'=1-(s')^2$ is at most $D$, so $s'\ge s$.
If $s'\ge1/2$, we have $Y_C\le3m/4<T_k(1/2)\le T_k(s)$.
If $s'<1/2$, we have $T_k(s')\le T_k(s)$ since $T_k$ decreases up to
$1/2$. Thus it suffices to prove the bound for the diameter of the
cycle. For $k=3$ and $s\ge0.382$, the test \eqref{dia:cycle-mass} gives
$e\le M_3(s)<E_3(s)$, since $(3s-1/2)^2<6(2s-1/2)^2$.
The right-hand side minus the left-hand side is positive at
$s=0.382$ and increases thereafter. For $k=4$, from $s=0.402$ the bound
$e\le1<E_4(s)$ suffices. For $k=5$, keep the diameter of the full
array and, from $s=0.389$, use $e\le1<E_5(s)$.
In both cases $E_k$ increases for $s>1/4$.

\paragraph{Monochromatic edges.}
The remaining intervals $[s_0,s_1]$ are $[0.327,0.382]$,
$[0.327,0.402]$ and $[0.360,0.389]$. Assume $e\ge E_k(s)$.
In the scale $p=d/D$, choose a diameter pair $P,Q$ and use the
notation and colours from the proof of Theorem~\ref{dia:high}.
On a monochromatic edge we have $p_{ij}\le f_\kappa(p_{ij})$ from
the proof of Theorem~\ref{len:ranges}. If such an edge meets $P$
or $Q$, its length is the smaller of the distances to $P,Q$,
so it is at most $1/[2(1-s)]$ by \eqref{dia:tri-test}.

Split each interval into subintervals $[a,b]$ of length $1/1000$.
When $E_k(a)>1$, the bound $e\le1$ suffices. When $E_k(a)=1$, the
same bound suffices for $s>a$. The left endpoint itself belongs
to the preceding interval, where $E_k$ at the left endpoint is
strictly below $1$. When $E=E_k(a)<1$, set
\[
 v=\begin{cases}
 \min\bigl((4+E)/5,\ (2+E-1/[2(1-b)])/2\bigr),&k=3,\\
 (2+E)/3,&k=4,5.
 \end{cases}
\]
The checker \path{066-krotkie/sprawdz.py} verifies $0<v<1$ and
$f_{\kappa(b)}(v)<v$ on these intervals. The function $f_\kappa$
decreases on $[0,1]$ and increases with $\kappa$, so every monochromatic
edge has $p_{ij}<v$.
The number of such edges on an odd cycle is odd. The total loss
$\sum_{ij\in C}(1-p_{ij})=1-e$ is at most $1-E$.
For $k=4,5$, three monochromatic edges would exceed that total,
so there is exactly one. For $k=3$, five monochromatic edges would
exceed the total. If there are three monochromatic edges, each
avoids $P$ and $Q$. Otherwise, those three edges would contribute
a loss greater than $3-1/[2(1-b)]-2v\ge1-E$.

\paragraph{Colour patterns.}
For $k=3,4$, start indexing the cycle at $P=0$. Choose the direction
so that $Q$ has index $d_0\in\{1,\ldots,k\}$. The colours of $P,Q$
are $0,1$. We check colour sequences satisfying the conditions on
monochromatic edges. Reflection and interchange of the diameter
endpoints give the same case in the new indices. For each pair
$c_i$ and $1-c_{(d_0-i)\bmod m}$, it suffices to take the
lexicographically smaller sequence. This gives eight cases for
the seven-cycle and ten for the nine-cycle.

For $k=5$, keep the diameter pair at indices $0,1$ and five
consecutive edges with the single monochromatic edge in the middle.
After relabelling the diameter endpoints, the six consecutive
positions at indices $2,\ldots,7$ have colours $0,1,0,0,1,0$.
For $m=5$, the first and last positions on these edges denote
the same point. The diameter endpoints may also appear among
these positions. Each occurrence has a separate index.
Repeated points are at distance zero, and their masses add.

\paragraph{Linear constraints.}
The set $B$ contains all cycle edges for $k=3,4$ and the five
selected edges for $k=5$. The remaining edges have $p_{ij}\le1$,
so
\[
  \sum_{ij\in B}p_{ij}-(|B|-1)\ge e\ge E_k(s).
\]
The variables are $p_{ij}\in[0,1]$ for $i<j$ and
$\kappa\in[\kappa(s_0),\kappa(s_1)]$. The function $E_k$, written in terms of $\kappa$, is
\[
 \frac{k-1}{4}+\frac{17k-13}{4}\kappa
 -(2k-3)\sqrt{\kappa(1+\kappa)}.
\]
It is convex because the square root in this formula is concave.
Replace $E_k$ by each of its five tangents at $\kappa(t)$ for
$t=s_0+j(s_1-s_0)/4$, $j=0,\ldots,4$. The tangent is
\[
 \frac{k-1}{4}-\frac{(2k-3)t}{2}
 +\left(\frac{17k-13}{4}-\frac{2k-3}{2}(t+1/t)\right)\kappa .
\]
After these five rows, the checker writes $p_{0d_0}\ge1$ and three
triangle inequalities for each triple of indices. For each $i$
other than the diameter endpoints, it then writes the comparison
of distances to $0,d_0$ determined by its colour, and
\[
 h_i\le \frac{s_1}{1-s_1},
 \qquad
 h_i\le (v+1)\kappa+\frac{1+\kappa}{4v}
 \quad\text{for }v=1/(2t),\quad t=s_0,\ (s_0+s_1)/2,\ s_1.
\]
These are linear inequalities, since $h_i=p_{i0}+p_{id_0}-1$,
and \eqref{dia:tri-test} and \eqref{dia:Mz} give $h_i\le H\le M_v(s)$.
For $k=5$, these rows use $d_0=1$. The next rows are mass tests
\[
 4\sum_{i<j}u_i u_j p_{ij}\le(1+\kappa)\left(\sum_i u_i\right)^2
\]
for vectors consisting of zeroes and at least three ones.
The certificate may also specify a different nonnegative integer
mass vector directly. The checker then generates the corresponding row.

\paragraph{Ptolemy's inequality and the certificate.}
On each box, for factors $x,y$ and endpoints $u,v$ of their
respective intervals, use the identity
\[
  xy=uy+vx-uv+(x-u)(y-v).
\]
On the left of Ptolemy's inequality, take two lower or two upper
endpoints to obtain a lower bound on the product. On the right,
bound each product from above by choosing one lower and one
upper endpoint. Each of the eight combinations gives a linear
row. For each quadruple of indices, the checker considers the
three choices of product on the left. The row index in \texttt{verify}
identifies the quadruple, the product and three bits selecting
the interval endpoints.

The file \path{066-krotkie/certyfikat.json} gives a tree for each
pair $(d_0,c)$ and a tree \texttt{path} for $k=5$.
A node $[j,L,R]$ bisects the interval for distance index $j$ and
passes the two halves to the corresponding branches.
A leaf gives a list of pairs, each with a row index or a mass vector
and a positive integer multiplier. Each row has zero on its
right-hand side and sign $\le$. Sum the left-hand sides with these
multipliers. To find the minimum of the resulting affine function
on the box, choose the endpoint of each variable's interval
according to the sign of its coefficient. The checker requires
a strictly positive minimum, which rules out the entire leaf.
It checks $64$, $200$ and $105$ leaves, respectively, and verifies
that the list of trees matches all colour patterns. The entire
verification uses only integers and fractions.
\end{proof}

\paragraph{Covering the remaining ranges.}
Lemma~\ref{len:short} gives \eqref{len:Ek} from $s=0.327$ for $k=3,4$
and from $s=0.360$ for $k\ge5$, since $E_5(s)\le E_k(s)$.
For $k\ge5$ between those values, apply Theorem~\ref{len:ranges}.
\[
\begin{array}{c|c|c}
s_-&s_+&v\\\hline
0.327&0.335&2.93\\
0.335&0.345&3.25\\
0.345&0.360&3.48
\end{array}
\]
At the left endpoint of each interval, check $(v-a)^2<4v(2-a)^2$.
Monotonicity of $(v-a)/(2-a)$ gives $e\le M_v(s)<E_5(s)\le E_k(s)$
throughout the interval. This gives \eqref{len:Ek} for all $k\ge2$.

\section{Three sites and equality conditions}\label{len:three-section}

Let $p=d/D$, where $D=1-s^2>0$. Fix a diameter pair $P,Q$ and
write $u_i=p_{iP}$, $v_i=p_{iQ}$, $h_i=u_i+v_i-1$.
For an odd cycle $C$, let $J=\sum_{i\in C}h_i$.
The inequality used in \eqref{dia:cycle-mass} gives
$g/D=J-e\ge0$. For $J<1$ we use a sharper bound.

\begin{lem}\label{len:colour-slack}
Assume $J<1$. Choose the colours of the cycle vertices independently
at random. At point $i$ the two colour probabilities are
$(1-u_i)/(1-h_i)$ and $(1-v_i)/(1-h_i)$.
Let $c_{ij}$ be the probability that edge $ij$ is monochromatic,
and let $L=\sum_{ij\in C}c_{ij}-1$. Then
\begin{equation}\label{len:colour-ineq}
  J-e\ge (1-J)\left(L+\sum_{ij\in C}(J-h_i-h_j)c_{ij}\right).
\end{equation}
\end{lem}

\begin{proof}
The probabilities are valid because $0\le h_i\le J<1$ and $u_i,v_i\le1$.
The number of edges joining different colours is even, giving $L\ge0$.
Ptolemy's inequality for the diameter pair and edge $ij$ gives
\[
 p_{ij}\le u_iv_j+v_iu_j
        =1+h_i h_j-(1-h_i)(1-h_j)c_{ij}.
\]
Sum over the edges. Subtracting $(1-J)L$ from the resulting
lower bound on $J-e$ leaves
\[
 \sum_{ij\in C}(J-h_i-h_j)c_{ij}
 -\sum_{ij\in C}h_i h_j(1-c_{ij}).
\]
In each outcome, choose one monochromatic edge $ab$. The sum of
the weights $J-h_i-h_j$ over monochromatic edges is at least
$J-h_a-h_b$. Each edge joining different colours has at least one
endpoint outside $\{a,b\}$. Assign the product $h_i h_j$ to one
such endpoint $i$. The sum assigned to point $i$ is at most $h_iJ$.
Thus the total of the products is at most $J(J-h_a-h_b)$, hence at
most $J$ times the sum of weights over monochromatic edges.
Averaging over the outcomes gives \eqref{len:colour-ineq}.
\end{proof}

\begin{lem}\label{len:three}
Assume $0<s<1/2$. Suppose there are points $P,Q,S$ whose distances in the scale $p$
satisfy $p_{PQ}=1$ and $p_{PS}=p_{QS}=(1+H)/2$.
Then every diameter pair coincides with $P,Q$ after identifying
points at zero distance. Every odd cycle satisfies $e\le H$.
At equality, one vertex coincides with $S$ and the other vertices
alternate between $P,Q$.
\end{lem}

\begin{proof}
Write $U=(1+H)/2$ and $a=1/(2s)=U/H$.
Masses $a,a,1$ on $P,Q,S$ saturate the mass test \eqref{dia:mass}
by the identity from the proof of Theorem~\ref{dia:high}.
Adding a small mass at $i$ gives
\[
   a(d_{iP}+d_{iQ})+d_{iS}\le a+1/2.
\]
Indeed, the derivative of the right-hand side of the mass test
minus the left-hand side is nonnegative in this direction.
Divide by $D$ and use $(a+1/2)/D-a=U$. This gives
\[
   0\le h_i\le H,\qquad p_{iS}\le U(1-h_i/H).
\]
Add Ptolemy's inequalities for edge $ij$ with pairs $PS$ and $QS$.
Substituting this bound gives
\begin{equation}\label{len:three-pt}
  2p_{ij}\le (1+h_i)(1-h_j/H)+(1+h_j)(1-h_i/H).
\end{equation}
Since $0<H<1$, the right-hand side is
$2-(1-H)(h_i+h_j)/H-2h_i h_j/H$. For a diameter pair we must have
$h_i=h_j=0$. Ptolemy's inequality with $P,Q$ then gives
\[
  1=p_{ij}\le u_i(1-u_j)+(1-u_i)u_j\le1.
\]
Equality in the last inequality forces $(u_i,u_j)=(0,1)$ or $(1,0)$,
so the pair coincides with $P,Q$.

Sum \eqref{len:three-pt} over the cycle and combine it with $g\ge0$.
\[
 e\le J,\qquad e\le 1-\frac{1-H}{H}J-\frac1H\sum_{ij\in C}h_i h_j .
\]
The first inequality suffices for $J\le H$, and the second for
$J\ge H$. If $e=H$, then $J=H$, $g=0$ and $h_i h_j=0$ on every edge.
Lemma~\ref{len:colour-slack} gives $L=0$, and each vertex with
positive $h_i$ is an endpoint of every edge with $c_{ij}>0$.
At least one such edge exists, so only its two endpoints can
have positive $h_i$. Adjacent $h_i,h_j$ have product zero and
$J=H>0$. Thus exactly one $h_i$ is positive, with value $H$.
The bound on the distance to $S$ gives $p_{iS}=0$.

When $e=H$, the sum of \eqref{len:three-pt} over the edges is
an equality. Every edge of the path left after deleting $i$ has
two zero values of $h_j$ and attains $p_{jk}=1$. By uniqueness of
the diameter pair, the remaining vertices alternate between $P$ and $Q$.
\end{proof}

\begin{lem}\label{len:short-equality}
Assume $z=1/(2s)>1$. If some odd cycle satisfies $k<z$ and $e=H$,
there are points $P,Q,S$ as in Lemma~\ref{len:three}.
\end{lem}

\begin{proof}
Fix any diameter pair $P,Q$. Since $H=M_z(s)$, the inequality
\eqref{dia:cycle-mass} for this cycle forces $g=0$, $\Phi=0$ and
saturation of the mass test for every diameter pair.
In particular, $J=e=H<1$. By \eqref{len:colour-ineq}, we have
$L=0$, so every outcome of positive probability has exactly one
monochromatic edge.
At most one vertex can take either colour. Changing the colour at
such a vertex moves the single monochromatic edge from one of its
incident edges to the other. If two positions allowed a change,
both would have to be endpoints of the same monochromatic edge.
After the first change, the second endpoint is no longer on the
new monochromatic edge. Independence would allow its colour to
change as well, producing more than one monochromatic edge.

A vertex $i$ with fixed colour has $d_{iP}=D$ or $d_{iQ}=D$.
In the second case, compare the saturated mass tests with
additional masses $z-k$ on the pairs $(P,Q)$ and $(i,Q)$.
In a saturated test, each point of positive mass has a weighted
distance sum equal to half the total mass. This follows by adding
and subtracting a small mass at that point. Point $i$ has positive
mass in both tests. The difference of its weighted distance sums
is $(z-k)d_{iP}=0$. Since $k<z$, we have $d_{iP}=0$.
In the first case the same argument shows that the point coincides
with $Q$.

Thus every vertex of fixed colour lies at one of the sites $P,Q$.
There is one vertex $S$ that can take either colour, since otherwise
the perimeter would be at most $(m-1)D$. Changing the colour of
$S$ moves the single monochromatic edge between the two edges
at $S$. The remaining path alternates, with $k$ vertices at each of
$P$ and $Q$. The total masses in the saturated test are therefore
$z,z,1$ on $P,Q,S$. The weighted distance sums at $P$ and $Q$ give
$d_{PS}=d_{QS}=z+1/2-zD=(1+s)/2$.
Dividing by $D$ gives $(1+H)/2$.
\end{proof}

\section{Packing without a cycle-length restriction}\label{len:packing}

Let $G$ be a finite simple graph, and let $w_e\ge0$ be its edge
weights, with total weight $W=\sum_e w_e$. Write $\kP(G,w)$ for the
maximum of $\sum_{ij\in E(G)}w_{ij}d_{ij}$ over admissible pseudometrics.
Let $C_j$ be simple odd cycles of lengths $m_j=2k_j+1$ with $k_j\ge1$.
Their weights $\lambda_j>0$ satisfy $\sum_{j:e\in C_j}\lambda_j\le w_e$
for each edge. Write $b=\sum_j\lambda_j>0$.

\begin{thm}\label{len:main}
If $W/b\ge4$, then
\begin{equation}\label{len:bound}
  \kP(G,w)\le W-b+\frac{b^2}{4(W-2b)}.
\end{equation}
Equality holds if and only if there is a tripartition $A,B,S$
with total weights between the classes given by
\begin{equation}\label{len:profile}
  (W_{AB},W_{AS},W_{BS})=(W-2b,b,b).
\end{equation}
Then $\operatorname{MaxCut}(G,w)=W-b$.
At equality in \eqref{len:bound}, every optimal pseudometric has
exactly three sites after we discard vertices with no positive-weight
incident edges and identify points at zero distance. Their distances are
\[
  d_{AB}=1-u^2,\qquad d_{AS}=d_{BS}=(1+u)/2,\qquad
  u=\frac{b}{2(W-2b)} .
\]
\end{thm}

Wang, Cao, Li and Gao obtained \eqref{len:bound} under the condition
$m_j\le2W/b-3$ for every $j$ in
\href{https://arxiv.org/html/2611.37796v1\#Thmtheorem23}{Theorem 23}.

\begin{proof}
Write $z=W/b-2\ge2$. Fix an admissible array of diameter $D=1-s^2$.
For $D=0$, the inequality is strict, so assume $D>0$.
Average over the cycles with weights $\lambda_j/b$.
The edge capacities give $\sum_j\lambda_j(2k_j+1)\le W$.
Split the weighted distance sum into the perimeters of the packed
cycles and the sum over the unused weight. Bound each distance in
the remainder by $D$. This gives
\begin{equation}\label{len:avg}
  2\mathbb E k+1\le W/b=z+2,\qquad
  \sum_{ij\in E(G)}w_{ij}d_{ij}\le bD(z+1+\mathbb E e).
\end{equation}
It suffices to show $\mathbb E e\le M_z(s)$, since
$bD(z+1+M_z(s))=W-b+b/(4z)$.

When $s\le1/4$, Theorem~\ref{dia:high} gives $e\le H$, and
\eqref{dia:Mz} gives $H\le M_z(s)$. When $s\ge1/2$, we have
$e\le1<M_z(1/2)\le M_z(s)$, since $M_z(1/2)=(z+1+1/z)/3>1$.

For $1/4<s<1/2$ write $a=1/(2s)\in(1,2)$.
The bound for $k=1$ and \eqref{len:Ek} for $k\ge2$,
together with $\mathbb E(k-1)\le(z-1)/2$, give
\begin{equation}\label{len:avg-sharp}
 \mathbb E e<H+\frac{s^2}{D}\frac{z-1}{2}(2-a)^2
 \le H+\frac{s^2}{D}\frac{(z-a)^2}{z}=M_z(s).
\end{equation}
If some positive-weight cycle has $k\ge2$, strictness follows from
\eqref{len:Ek}. If all have $k=1$, the conditions $a<2$ and $z>1$
suffice. The second inequality follows from monotonicity of
$F(v)=(v-a)^2/(v(v-1))$ on $[2,z]$.
Its derivative has the sign of the product $(v-a)((2a-1)v-a)>0$.

\paragraph{Equality.}
By \eqref{len:avg-sharp} and the bound for $s\ge1/2$, equality requires $s\le1/4$. Equations \eqref{dia:Mz} and \eqref{len:avg}
then give $s=1/(2z)$, and each cycle in the packing satisfies
$e=H$. Each edge with positive unused weight has length $D$.
There is a cycle with $k<z$, since $\mathbb E k\le(z+1)/2<z$.
Lemma~\ref{len:short-equality} gives three sites $P,Q,S$.
By Lemma~\ref{len:three}, each packed cycle contributes one edge
of each type $AS$ and $BS$, where $A,B$ are the classes of $P,Q$.
The other edges of the cycle join $A$ to $B$. Uniqueness of the
diameter pair in the quotient forces all unused weight to join
$A$ to $B$ as well. Thus each vertex incident to an edge of positive
weight belongs to one of the three classes. The other vertices
may be assigned arbitrarily. This gives \eqref{len:profile}.

Conversely, for that profile the array in the proof of
Theorem~\ref{dia:high} at $s=u$ gives
$(W-2b)(1-u^2)+b(1+u)=W-b+b^2/[4(W-2b)]$.
Every cut loses at least $b$, since at least one edge from each
packed cycle lies outside the cut and the cycle weights respect
the capacities. The cut between $B$ and $A\cup S$ loses exactly $b$.
\end{proof}

\ifdefined\FullPackingPaper\else
\paragraph{Sharpness with two lengths.}
Fix $h\ge4$, $b>0$ and odd $m>2h-3$.
Take a triangle and a cycle of length $m$ with one common vertex.
Assign weight $b(m-h)/(m-3)$ to the triangle and each of its edges,
and weight $b(h-3)/(m-3)$ to the other cycle and each of its edges.
Both weights are positive and sum to $b$. The total edge weight
is $W=bh$. Put the common vertex in $S$, and put the remaining
vertices on each cycle alternately in $A,B$. The profile satisfies
\eqref{len:profile}, so equality holds. Both cycles are needed to
obtain packing weight $b$, since they are the only simple cycles
in the graph and each has capacity less than $b$.

\begin{cor}\label{len:omega}
If $\omega$ is the maximum weight of a fractional packing of odd
cycles and $W>0$, we may take $b=\min(\omega,W/4)$ in \eqref{len:bound}.
This is the best choice in the range of the theorem.
\end{cor}

\begin{proof}
Scale the cycle weights of a maximum packing if necessary.
For $b=0$, the bound $W$ follows from $d_{ij}\le1$.
For $0<b\le W/4$, the derivative of the right-hand side of
\eqref{len:bound} with respect to $b$ is $-1+u+2u^2<0$, since $u\le1/4$.
\end{proof}

\fi
\paragraph{Verification.}
Run the following commands from the repository root.
\begin{verbatim}
python -B -X utf8 paper/v4.0/data/051-srednica/sprawdz.py
python -B -X utf8 paper/v4.0/data/054-dalsza-srednica/sprawdz.py
python -B -X utf8 paper/v4.0/data/065-dodatkowe-przedzialy/sprawdz.py
python -B -X utf8 paper/v4.0/data/066-krotkie/sprawdz.py
python -B -X utf8 paper/v4.0/data/067-cztery/sprawdz.py
\end{verbatim}
Checker 065 also runs certificate 058. Checker 067 checks the
transitions between ranges, the identities used in Lemma~\ref{len:three}
and the profiles for different even lengths.

\end{document}